\documentclass[12pt,oneside]{article}
\usepackage[letterpaper,textwidth=5.42in,textheight=7.96in,centering,headheight=16pt,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{19,77,89}
\usepackage[colorlinks,linkcolor=ink,urlcolor=ink,citecolor=ink,bookmarksnumbered,pdfauthor={},pdftitle={Average-case tensor isomorphism over finite fields under orthogonal and unitary actions}]{hyperref}
\let\ordinarysection\section
\renewcommand{\section}{\clearpage\ordinarysection}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\thispagestyle{empty}
\noindent{\color{ink}\rule{\linewidth}{1.3pt}}\par
\vspace{.18in}
{\raggedright\huge\bfseries Average-case tensor isomorphism over finite fields under orthogonal and unitary actions\par}
\vspace{.32in}
\noindent{\color{ink}\large\bfseries Abstract}\par\medskip
\noindent
We give a deterministic polynomial-time partial decision algorithm for equivalence of rectangular three-tensors under three independent standard orthogonal or unitary groups over finite fields. It recognizes an invariant set of sources and decides equivalence to every target on this set. Recognition has probability bounded below by an absolute positive constant in every format. If all dimensions are at least two and the median dimension is \(b\), the rejection probability for a uniform source is \(O((1+\log b)^2/b)\), uniformly in the field and the aspect ratios.

The algorithm tests two algebras generated by ordered contractions. The proof combines a sieve for primary summands of self-adjoint operators, conditional Fourier estimates for Gram matrices and a generation bound for a shifted low-rank operator paired with an independent self-adjoint operator. A separate argument treats a bounded median dimension. In the matrix case a signed polynomial count controls the determinant constraint. We also count the isometries between tensors satisfying the algebra tests. The same method applies to labeled tensors of arbitrary order through a grouping rule and a linear test on a large subspace. In characteristic two the orthogonal action preserves the standard symmetric bilinear form.
\clearpage
\tableofcontents
\clearpage
\section{Recognition and decision}

Three independent changes of coordinates provide considerable freedom. A contraction kills two of the changes, leaving conjugation by the third. This observation gives an inexpensive necessary test for equivalence. Its usefulness as a sufficient test depends on a different question. Can one recover enough of two changes of coordinates to leave an extension problem for the last one?

We study that question with one random input. A positive answer for a source must work simultaneously against every target, including a target deliberately chosen after seeing the source. For instance, it is insufficient that two random inputs can usually be distinguished by their first Gram matrices. Our algorithm may report that a source is outside its domain. Inside the domain it is exact. This distinction lets the user check the hypothesis on each input.

\subsection{Actions, parameters and statement}

Sort the dimensions and write the tensor as \(A_{ijk}\), with
\[
 1\le i\le a,\quad 1\le j\le c,\quad 1\le k\le b,
 \qquad 1\le a\le b\le c.
\]
Permuting the three factors does not change equivalence. Ties are broken by a fixed ordering.

In the orthogonal case \(K=\mathbb F_q\), the group on a factor of dimension \(n\) is exactly
\[
 O_I(n,K)=\{P:P^TP=I\}.
\]
This is the standard symmetric bilinear group, including characteristic two. The action of a quadratic-form orthogonal group in that characteristic is a separate problem. In the unitary case \(K=\mathbb F_{q^2}\), put \(\bar x=x^q\), \(X^*=\bar X^T\), and use \(U(n,q)=\{P:P^*P=I\}\). In the orthogonal case bar is the identity and star is transpose. Tensor action is
\[
 ((P,Q,R)A)_{ijk}
 =\sum_{i'j'k'}P_{ii'}Q_{jj'}R_{kk'}A_{i'j'k'}.
\]

A source is uniform when all its entries are independent uniform elements of \(K\).
\begin{theorem}[Uniform recognition]\label{main}
There are absolute constants \(\delta>0,C>0\), an invariant source predicate and a deterministic algorithm with the following properties. For each accepted \(A\) the algorithm decides equivalence to every \(B\) of the same format. Every format and field has acceptance probability at least \(\delta\). If \(a\ge2\), then
\[
 \Pr[\text{source rejected}]\le
 \min\{1,C(1+\log b)/\sqrt b\}. \tag{1}
\]
For any prescribed constant \(b_0\) one can accept all inputs with \(b\le b_0\). With a polynomial-basis presentation of the field, recognition and decision together have bit cost
\[
 ((abc+1)(1+\lceil\log_2 q\rceil))^{O(1)}. \tag{2}
\]
The exponent may depend on the prescribed cutoff.
\end{theorem}

Here and below \(\log\) without a subscript is natural. In a polynomial-basis presentation the input includes the characteristic and an irreducible monic relation over the prime field. We assume valid presentations, shared by the two tensors. Declining a source says nothing about its equivalence to the given target. The bound in (1) in particular covers a fixed first dimension of two and an arbitrarily fast growing third dimension. It does not give a vanishing error in the matrix problem \(a=1\).

\subsection{Earlier work and scope}

The complexity of tensor actions by classical groups and their relations to general linear actions are studied by Chen, Grochow, Qiao, Tang and Zhang \cite{CG}. The finite-field question appears in Chizewer, Everett, Mithal and Qiao \cite[Open problem 4]{CEMQ}, whose random-tensor results concern orthogonal and unitary actions in the real and complex settings. A related formulation is Problem 1.8 of the first version of Li, Li, Qiao, Tao and Wang \cite{LL1}. One must specify the version here. The revised article \cite[Theorem 1.4]{LL2} gives a randomized polynomial-time theorem for the orthogonal action with three equal dimensions over odd fields, with a polynomially small exceptional fraction. That range overlaps the present theorem. We make no comparison between the polynomial exponents in that result and (1).

Our purpose is to give one deterministic decision method covering also the unitary action, even characteristic and rectangular formats with no aspect-ratio constraint. The proof uses self-adjoint operators with large irreducible primary blocks. Requiring a complete set of distinct eigenvalues in the ground field would fail once the dimension exceeded the field size. Even a squarefree characteristic polynomial is a costly restriction for fixed fields. We ask for one usable block and design the actual decision test so that it need never find the block.

Ganz \cite[Section 10.4]{Ganz} discusses exact transporter counts for orthogonal and unitary actions on two recognizable classes, including a class defined by full matrix algebras. We use the same basic algebraic distinction. We include the decision derivation so that the correspondence between the ordered families and the probabilistic analysis is explicit. Section 12 gives a further derivation by successive extensions, together with the density consequence of (1). The qualitative counting result for those classes is already in \cite{Ganz}.

Here the average concerns the distribution of the domain of an exact partial algorithm. We give no bound on the expected cost of attaching an exhaustive procedure on rejected inputs. Nor do the results classify or canonize all orbits. A decision without a witness can be easier in our bit model. In particular it suffices to determine whether a multiplier lies in a specified image of a power map.

\subsection{Why the proof has two probability spaces}

Write the middle flattening as \(F:K^{ab}\to K^c\). Its Gram \(S=FF^*\) is equivariant for the middle action. For each power of \(S\) we form a contraction on the \(b\)-space. The family of contractions changes by simultaneous conjugacy, so if the family generates the full algebra the third change of coordinates is forced up to a scalar. A second family then does the same for the first change of coordinates. The remaining question concerns the extension of a map on the column space of \(F\).

To understand why the first family generates, suppose for the moment that a nonsingular subspace \(W\) is a primary summand of \(S\) on which \(S\) is invertible. The projection to \(W\) along its perpendicular is a polynomial in \(S\) if the two spectra are relatively prime. Consequently the contraction on \(W\) and the complementary contraction both lie in the tested algebra. In coordinates adapted to \(W\) the tensor has two parts. Invariance forces orthogonality relations between them. Treating the complementary part as fresh randomness without imposing those relations would give an incorrect distribution.

There are two ways in which we use \(W\). First the spectral analysis proves that a suitable \(W\) exists with high probability. For this purpose we may pass from a Gram matrix to an auxiliary uniform operator and back. When \(c>ab\), we must do this on the smaller side of the flattening. Otherwise even a rank test could distinguish the actual and auxiliary distributions extremely well.

Second we estimate a joint failure probability for each \emph{fixed} \(W\). We use the original tensor measure for this estimate. Conditional on a full row rank condition inside \(W\) and on invariance, the complementary rows are independently uniform in an annihilator. The cost of the invariance equations offsets the number of possible subspaces. Because we condition only on these equations and the row rank, we retain an explicit distribution for the annihilator. Section 6 uses that distribution to estimate the Fourier coefficients of the complementary contraction. Appendix A supplies a generation estimate for an independent comparison operator. A union bound then connects this calculation to the spectral existence argument.

These two uses of \(W\) explain why we can work with a spectral event which would be expensive to impose on the conditional distribution. In particular we never condition the fixed-subspace calculation on the event that the complementary spectrum avoids specific irreducibles.

\subsection{How the cases fit together}

Sections 2--9 assume \(2\le a\le b\le c\). Once \(b\) exceeds a sufficiently large absolute cutoff they give a density of at least \(1/2\). Section 10 works for \emph{all} \(a\) with \(b\) bounded and accepts every source in that range. This matters even when only a positive density is sought, since the field and \(c\) may both be unbounded. Section 11 treats \(a=1\) above the cutoff. Section 12 combines the bounds, improves (1) to \(O((1+\log b)^2/b)\) by conditioning on form orbits and counts the maps on the two-algebra class. Section 13 gives an extension to higher orders.

All dimension bounds are in the field of the matrices unless explicitly stated otherwise. In auxiliary counts \(Q\) sometimes denotes the size of this field, so \(Q=q^2\) for Hermitian spaces. This local notation is independent of the letter \(Q\) for a middle isometry. We write a form as \(B(x,y)=x^*Jy\), linear in its second variable. A nonsingular subspace is one on which the restriction of the form is nondegenerate.

\section{Recognizing a source by ordered contractions}
Flatten \(A\) into \(F\in K^{c\times ab}\), with \(F_{j,(i,k)}=A_{ijk}\), and set
\[
 S=FF^*,\qquad
 (R_t)_{k\ell}=
 \sum_{i,j,h}(S^t)_{hj}A_{ijk}\overline{A_{ih\ell}},
 \quad 0\le t<c.
 \tag{3}
\]
In particular \(R_0\) is the ordinary small-factor Gram. The order \(hj\) in (3) is essential in the unitary case.

Equivalently, write \(B_i=(A_{ijk})_{j,k}\in K^{c\times b}\). Then
\[
 R_t=\sum_i B_i^T\overline{S^t}\,\overline{B_i}.
 \tag{4}
\]
Since \(S^t\) is self-adjoint, every \(R_t\) is self-adjoint.

Let \(A_k=(A_{ijk})_{i,j}\in K^{a\times c}\), and put
\[
 Z_{k\ell}=A_k A_\ell^*,\qquad Z_{k\ell}^*=Z_{\ell k}.
 \tag{5}
\]
Define \(G(A)\) by the two conditions
\[
 K[R_0,\ldots,R_{c-1}]=\operatorname{Mat}_b(K),
 \qquad
 K[Z_{k\ell}:1\le k,\ell\le b]=\operatorname{Mat}_a(K).
 \tag{6}
\]
Here generated algebra always means the unital algebra.

To compute such an algebra, retain a basis of matrix words, starting with \(I\). Multiply each newly retained word on the left by every supplied generator and retain an output exactly when it increases the span. At most \(n^2\) words are retained in \(\operatorname{Mat}_n(K)\). Once the queue is empty, its span contains \(I\), is invariant under left multiplication by every generator, hence contains every word. Conversely every retained word belongs to the generated algebra. This proves both termination and the correctness of the dimension-\(n^2\) test.

Under tensor equivalence, direct substitution in (4) gives
\[
 S((P,Q,R)A)=Q S(A)Q^*,\qquad
 R_t((P,Q,R)A)=R R_t(A)R^*.
 \tag{7}
\]
For example \(Q^T\overline Q=I\) cancels the middle-factor matrices in (4), while \(\sum_iP_{ii'}\overline{P_{ii''}}=\delta_{i'i''}\) cancels the first factor.
The list (5) changes by conjugation by \(P\) and the invertible coefficient transformation \(R\otimes\bar R\) on its ordered pair labels. Thus its span, and therefore its generated algebra, is conjugated. Both tests in (6) are invariant.

\section{Exact decision without constructing scalar normalizations}
\subsection{Ordered intertwiner lines}

Suppose \(M_j\) generates \(\operatorname{Mat}_n(K)\). Solve
\[
 X M_j=N_j X\quad\hbox{for every label }j.
 \tag{8}
\]
A nonzero solution is invertible because its kernel is invariant under every \(M_j\), hence under every matrix, and cannot be the whole space. If \(X,Y\) are nonzero solutions, \(X^{-1}Y\) commutes with every matrix, so it is scalar. To see the last assertion directly, commute with every diagonal matrix unit and then every off-diagonal matrix unit. Thus the solution space is either zero or a line.

If the two ordered lists have matching adjoint mates, taking the adjoint of the mate equation gives \(M_jX^*=X^*N_j\). Multiplying by \(X\) and using (8) proves that \(X^*X\) commutes with every \(M_j\). Consequently
\[
 X^*X=dI,\qquad d\ne0.
 \tag{9}
\]
In the unitary case \(d=\bar d\). These conclusions use the full generated algebra, not the insufficient assertion that the original generators have scalar commutant.

In odd-characteristic orthogonal groups, a scalar multiple of \(X\) is an isometry exactly when \(d\) is a square. This is decided by \(d^{(q-1)/2}=1\). No square root need be constructed. In characteristic two every nonzero element is a square and its unique root is a power of Frobenius. In the unitary case the norm map onto \(\mathbb F_q^\times\) is surjective, so every \(d\ne0\) in that field can be normalized existentially.

For norm surjectivity, recall that \(K^\times\) is cyclic of order \(q^2-1\), and \(z\mapsto z^{q+1}\) has image of order \(q-1\), contained in the fixed field. Cyclicity follows from the elementary fact that a polynomial of degree \(r\) has at most \(r\) roots. Indeed the exponent of any finite multiplicative subgroup must equal its order, and in a finite abelian group an element attains the exponent by combining its prime-power components.

\subsection{First and second unnormalized factors}

Compute the source and target \(R_t\) and solve
\[
 X R_t(A)=R_t(B)X.
\]
Reject if there is no nonzero solution. Compute \(d_b\) from \(X^*X=d_bI\). In the odd orthogonal case reject if \(d_b\) is nonsquare.

Act on the target's \(b\)-factor by \(X^{-1}\), giving slices \(Y_k\). Do \textbf{not} treat \(X\) as an isometry. The correct second target list is
\[
 N_{k\ell}=d_b\,Y_kY_\ell^*.
 \tag{10}
\]
Solve
\[
 P_0 Z_{k\ell}=N_{k\ell}P_0.
 \tag{11}
\]
Reject if its solution space is zero. Otherwise \(P_0\) is invertible, \(P_0^*P_0=d_aI\), and \(d_a\) is fixed by conjugation. Reject a nonsquare \(d_a\) in odd orthogonal characteristic.

Here is completeness of these tests. If \(B=(P,Q,R)A\), the first intertwiner is \(X=uR\) for some nonzero scalar \(u\). Thus \(d_b=u\bar u\) and
\[
 Y_k=u^{-1}P A_k Q^T,\qquad
 d_bY_kY_\ell^*=P Z_{k\ell}P^*.
\]
Equation (11) has the actual \(P\) as a solution. Its chosen solution is \(P_0=vP\), with \(d_a=v\bar v\). Neither rejection can occur for an equivalent target. Notice that omitting \(d_b\) in (10) would invalidate this argument.

\subsection{The remaining factor}

Form the tensor \(C=(P_0,I,X)A\), and flatten \(C,B\) along their \(c\)-factor into matrices \(H,D\in K^{c\times ab}\). Put
\[
 s=(d_a d_b)^{-1}.
 \tag{12}
\]

In odd characteristic and in the unitary case, accept exactly when
\[
 \ker H=\ker D,\qquad D^*D=sH^*H.
 \tag{13}
\]
Both are direct linear-algebra tests.

Why is (13) sufficient without constructing roots? The individual normalization tests already prove existence of scalars \(\alpha,\beta\) satisfying
\[
 \alpha\bar\alpha=d_a^{-1},\qquad
 \beta\bar\beta=d_b^{-1}.
\]
Then \(\alpha P_0\) and \(\beta X\) are isometries. Put \(\lambda=\alpha\beta\). Scaling \(H\) by \(\lambda\ne0\) does not change its kernel, and its pulled-back form is \(sH^*H\). Thus (13) defines an isometry
\[
 \lambda Hx\longmapsto Dx
\]
between the two image subspaces. Witt extension supplies an ambient isometry \(Q\), so
\[
 B=(\alpha P_0,Q,\beta X)A.
\]
Witt's lemma applies to arbitrary isometric subspaces of a nonsingular ambient symmetric space in odd characteristic or a nonsingular Hermitian space. See \cite[Theorem 3.4]{SW}. This is an existence argument in the correctness proof, not a root-finding subroutine.

Necessity follows from the completeness calculation above. If \(X=uR\), \(P_0=vP\), then \(D=(uv)^{-1}QH\), giving (13). No search over possible signs or norm-one scalars is needed.

\subsection{Characteristic two and its canonical marker}

For \(O_I(c,K)\) in characteristic two, put \(e=(1,\ldots,1)^T\). Then
\[
 x^Te=\sqrt{x^Tx}.
\]
Every ambient isometry fixes \(e\). Compute the unique \(\lambda\) with \(\lambda^2=s\), explicitly \(\lambda=s^{q/2}\). Accept exactly when
\[
 \ker[\lambda H\mid e]=\ker[D\mid e],
 \qquad D^TD=sH^TH.
 \tag{14}
\]
The cost of \(\lambda\) is \(O(\log q)\) field multiplications by repeated squaring, not randomized square-root search.

For completeness, the marked extension argument is short. An isometry \(f:U\to U'\) between subspaces containing \(e\) and fixing \(e\) extends one dimension at a time. For \(x\notin U\), solve
\[
 B(y,f(u))=B(x,u)\quad(u\in U).
\]
Nonsingularity makes the two pairing maps onto \(U^*\) surjective, with equal finite fiber sizes. The points in the first fiber which lie in \(U\) correspond bijectively, under \(f\), to points in the second fiber lying in \(U'\). Since the first fiber contains \(x\notin U\), the second contains a point \(y\notin U'\). The equation for \(u=e\) forces \(B(y,y)=B(x,x)\). The extension sending \(x\) to \(y\) therefore preserves every pairing and stays injective. Iteration proves extension.

The kernel condition in (14) defines exactly such a partial map on the augmented images. Its form condition follows from the original Gram equality since pairings of a column with \(e\) are determined by the unique square roots of its self-pairings. Hence (14) is necessary and sufficient.

Individual roots for \(d_a^{-1}\) and \(d_b^{-1}\) exist uniquely and their product is this \(\lambda\). Conversely the actual equivalence forces precisely the same \(\lambda\), so no marker-compatible choice has been discarded.

This proves exact decision on all recognized sources, in every characteristic and against every target, with no rank hypothesis.

\subsection{A complete small example}

Work over \(\mathbb F_5\) with the standard bilinear forms and let
\[
 a=b=c=2,\qquad A_1=I,\quad
 A_2=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
The middle Gram is \(A_1^TA_1+A_2^TA_2\). In the notation above
\[
 S=\begin{pmatrix}2&1\\1&3\end{pmatrix},\quad
 R_0=\begin{pmatrix}2&2\\2&3\end{pmatrix},\quad
 R_1=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
For instance the off-diagonal entry of \(R_1\) equals
\(\operatorname{tr}(A_1 S A_2^T)=6=1\) in the field, and its last diagonal entry is \(10=0\). Then \(R_0-2I-2R_1\) is the second diagonal matrix unit. Multiplying on either side by \(R_1\) gives the off-diagonal units. In (5) the two cross terms give \(A_2,A_2^T\), so subtracting \(I\) gives both off-diagonal units there as well. Both algebras are full even though \(S\) is nonzero with \(S^2=0\). In particular existence of the spectral block used in the probability proof is unnecessary for recognition.

As target take the source with \(A_1,A_2\) interchanged along the last mode. Write \(J=R_1\) for the swap matrix in this example. A possible first intertwiner is \(X=2J\), which has \(d_b=4\). Acting by \(X^{-1}\) leaves slices \(3A_k\), so their ordered products are \(4Z_{k\ell}\). Multiplying by \(d_b\) restores the original list. Without that correction the equation for \(Z_{11}=I\) alone would force any candidate intertwiner to satisfy \(P_0=4P_0\), excluding every nonzero solution.

Take \(P_0=I\) after correction. In (12) we have \(s=4\) and \(H=2D\), so (13) holds, since \(4\cdot4=1\) in the field. This example exhibits the effect of the arbitrary generator of a line even when the target is a coordinate permutation.

\subsection{Two ways in which a Gram test can fail}

Consider the binary dot product on \(\mathbb F_2^4\). The one-column matrices \(x=(1,1,1,1)^T\) and \(y=(1,1,0,0)^T\) have equal zero Grams and both have zero kernel. They cannot be equivalent because the first is the canonical vector. Appending \(e=x\) makes the discrepancy explicit. The first pair of columns is dependent and the second independent.

There is a different obstruction over \(\mathbb F_5\). With \(x=(1,2)^T\), the arrays \([x\mid0]\) and \([0\mid x]\) of ordered columns have equal zero Gram and equal rank, but unequal kernels. No linear map can take the first ordered array to the second. Both examples concern the remaining extension problem, with the labels of the columns already prescribed. They show why a rank test together with Gram equality would be insufficient there.

\section{The second algebra has exponentially small failure}
Four independent uniform \(n\times n\) matrices generate the full matrix algebra with probability at least \(3/8\), for every \(n\ge2\).

A nongenerating tuple lies in a maximal proper unital subalgebra. A reducible maximal subalgebra is the stabilizer of a proper nonzero subspace. For a \(k\)-space its codimension is \(k(n-k)\). With \(Q=|K|\) and the Gaussian bound
\[
 \genfrac{[}{]}{0pt}{}{n}{k}_Q\le4Q^{k(n-k)},
 \tag{15}
\]
the union bound for four matrices is at most
\[
 4\sum_{k=1}^{n-1}Q^{-3k(n-k)}
 \le4(n-1)Q^{-3(n-1)}\le\tfrac12.
\]
For an irreducible algebra, its commutant is a finite division ring, hence by \cite{Wed} a field \(E\), and finite-dimensional density \cite{Jac} gives the algebra \(\operatorname{End}_E(K^n)\). Properness implies \([E:K]\ge2\), so its dimension is at most \(n^2/2\). For a maximal such algebra, the centralizer of any nonscalar element of \(E\) is exactly that algebra because it is a proper algebra containing it. Choosing one such matrix injects these maximal algebras into \(\operatorname{Mat}_n(K)\). Their combined four-tuple failure is therefore at most \(Q^{n^2}Q^{-2n^2}=Q^{-n^2}\le1/16\).
Success is at least \(7/16\), and the weaker \(3/8\) suffices.

Partition the \(b\) independent raw slices \(A_k\) into five-slice blocks. In a block call them \(X,Y_1,\ldots,Y_4\). Because \(a\le c\), \(X\) has row rank \(a\) with probability
\[
 \prod_{i=0}^{a-1}(1-Q^{i-c})\ge\tfrac14.
\]
Given such an \(X\), each \(Y_j\mapsto XY_j^*\) is surjective onto \(\operatorname{Mat}_a(K)\), with equal fibers. Its four outputs are independent and uniform. Thus a block succeeds with probability at least \(3/32\). Blocks are independent raw-coordinate events, and a successful block is contained in the full cross-Gram list. Therefore
\[
 \Pr[K[Z_{k\ell}]\ne\operatorname{Mat}_a(K)]
 \le(29/32)^{\lfloor b/5\rfloor}.
 \tag{16}
\]
This probability is unconditional. We never condition it on successful recovery of the other factor.

The elementary product bound used here and in (15) is \(\prod_{j=1}^m(1-Q^{-j})\ge1/4\). At \(Q=2\), the first two factors give \(3/8\), and the remaining product is at least \(1-\sum_{j\ge3}2^{-j}=3/4\). Shorter products and larger \(Q\) only improve it.

\ordinarysection{Generation from a hyperbolic summand}
Appendix A proves the following estimate with an absolute constant.
\[
 \Pr[K[H,T]\ne\operatorname{Mat}_n(K)]
 \le640q^{-r/128},
 \qquad256\le r\le n/2,
 \tag{17}
\]
where \(H=H_0+S_0\), \(H_0\) is the Gram from \(r\) independent hyperbolic coordinates, and \(S_0\) is any fixed self-adjoint shift. \(T\) is independent uniform self-adjoint, or uniform alternating-associated in characteristic two. In the unitary case \(q\) denotes the fixed-field size.

When the complementary form is alternating the shift may still have nonzero diagonal. This distinction explains the formulation in the appendix.

Here is why the stronger theorem follows from the same proof. For each fixed first vector in every hyperbolic pair, the anchor is an additive function of the second vectors. The inverse image of any coset of an additive subgroup is empty or a coset of the inverse image of the subgroup. Therefore for every linear event \(L\),
\[
 \Pr[H_0+S_0\in L]\le\Pr[H_0\in L].
 \tag{18}
\]
No property of \(S_0\) is used in (18). The anchor proof applies this separately to preserving a fixed subspace and commuting with a fixed embedded field.

For the reducible alternative, self-adjointness of \(H\) and \(T\) makes the perpendicular of a common invariant subspace invariant. The proof bounds its probability by \(384q^{-r/128}\) using preservation codimensions. It does not use alternation of \(H\).

For the irreducible proper alternative, the \emph{entire commutant} is an adjoint-stable extension field. Self-adjointness of the two generators suffices for adjoint stability. The compatible-field/form incidence count bounds the weighted commuting probabilities by \(16q^{2n}\) for each degree and involution, while the anchor's probability of commuting with a fixed field is at most \(8(r+1)q^{-nr/8}\). Summing yields \(256q^{-r/128}\). Neither count uses alternation of the shift. Thus both alternatives remain exhaustive and all estimates remain unchanged. This proves (17) with the stated strengthening.

If an anchor Gram has more than \(r\) columns, split its nonsingular column form as a hyperbolic \(r\)-summand and a residual summand. After an invertible coordinate change the column blocks are still independent uniform matrices. Condition on the residual columns and apply (17) with their contribution as the fixed self-adjoint shift. This justifies unrestricted extra anchor coordinates.

Over finite fields a nonsingular symmetric form in odd characteristic has anisotropic residual dimension at most two. For a Hermitian form the bound is one. For the former, any ternary diagonal form has a nontrivial zero because the sets of possible values of two nonzero scalar multiples of squares each have \((q+1)/2\) elements, so their suitable translates intersect. Split off a hyperbolic plane and iterate. For Hermitian forms, norm surjectivity supplies isotropic vectors in dimension at least two, and the same splitting works.

In characteristic two a nonsingular nonalternating symmetric form is congruent to \(I_m\). This can also be seen by using its canonical vector. In odd dimension it splits off a nonsingular line with alternating perpendicular. In even dimension the canonical vector and a vector pairing nontrivially with it span a nonsingular two-space with alternating perpendicular. Alternating nonsingular spaces split into hyperbolic planes. Consequently a nonsingular symmetric column form of dimension \(v\) contains an even-dimensional hyperbolic summand of dimension at least \(v-2\).

One elementary justification of the congruence assertion avoids circular use of the canonical-vector description. Repeatedly split off nonzero self-pairing lines, rescale each by its unique square root, and stop only if the remaining form is alternating. At least one unit line has been split off. A unit vector \(z\) perpendicular to a hyperbolic pair \(u,v\) can be replaced, together with that pair, by the orthonormal triple \(z+u,z+v,z+u+v\). Absorb each remaining hyperbolic plane in this way to obtain \(I_m\), and then apply the canonical-vector description above.

For the column dimension \(v=ad\) used below, we can therefore choose an even \(r\le b/2\) with
\[
 r\ge\min(b/2,ad-2)-2.
 \tag{19}
\]

\ordinarysection{Conditional Gram mixing averaged over the anchor}
This is the step which permits a bound in the median \(b\), rather than the possibly fixed minimum \(a\). A worst-case codimension estimate is insufficient.

\subsection{Exact intersection count and rank restriction}

Let \(L\) be a uniform \(d\)-subspace of a \(v\)-dimensional dual space over \(\mathbb F_Q\), and let \(I\) be a fixed \(t\)-subspace. With \(u=\dim(L\cap I)\),
\[
 \Pr[u]=
 \frac{\genfrac{[}{]}{0pt}{}{t}{u}_Q\genfrac{[}{]}{0pt}{}{v-t}{d-u}_Q
 Q^{(t-u)(d-u)}}{\genfrac{[}{]}{0pt}{}{v}{d}_Q}
 \le16Q^{-u(v-t-d+u)}.
 \tag{20}
\]
The exact formula chooses the intersection, the projection to the quotient by \(I\), and the graph of a map into \(I/(L\cap I)\). The upper bound follows from (15) and the lower bound \(\genfrac{[}{]}{0pt}{}{v}{d}_Q\ge Q^{d(v-d)}\), obtained by comparing corresponding numerator and denominator factors in its product formula. Infeasible \(u\) have probability zero.

Let a reflexive bilinear or sesquilinear form induce \(f:V\to V^*\), of rank \(t\), and set \(E=\operatorname{ann}(L)\). Reflexivity identifies \(\operatorname{im}f\) with the annihilator of its radical. Therefore
\[
 \dim f(E)=t-u,\qquad
 \operatorname{rank}(f|_{E\times E})\ge\max(t-2u,0),
 \quad u=\dim(L\cap\operatorname{im}f).
 \tag{21}
\]
For detail, if the radical is \(R\), then
\(\operatorname{ann}(E+R)=L\cap R^\perp\) has dimension \(u\).
Consequently \(\dim E-\dim(E\cap R)=t-u\).
Passing from \(V^*\) to \(E^*\) kills at most the additional \(u\)-dimensional intersection with \(L\). The Hermitian version uses the conjugate dual. The dimensions and counting are unchanged.

\subsection{The characters of the output space}

We detail the contraction used below. Set \(V=\operatorname{Mat}_{a,b}(K)\), and view each sampled vector \(v_i\) as an array of \(a\) rows of length \(b\). Write \(x_{ip}\) for row \(p\), viewed as a column. For a nonsingular sample form with matrix \(J\) of size \(c-d\), the output is
\[
 T=\sum_{i,j,p}\overline{J_{ij}}\, x_{ip} x_{jp}^*.
\]
Equivalently this is the sum over \(p\) of column Grams with column metric \(\bar J\). Replacing the ordered sample basis by an invertible one preserves the uniform law on \(E^{c-d}\), so one can compute in a diagonal or a hyperbolic basis as appropriate. In the even bilinear case an alternating \(J\) produces an alternating \(T\), as seen by pairing \(ij\) with \(ji\) on the diagonal.

Choose a nontrivial additive character \(\psi\) of \(\mathbb F_q\). If \(D\) is an \(\mathbb F_q\)-space, every additive character is \(\psi\circ l\) for a unique \(\mathbb F_q\)-linear functional \(l\) on \(D\). A nonzero difference of functionals is onto, proving injectivity, and the two sets have the same cardinality. Thus it is enough to describe the possible functions \(x\mapsto l(xx^*)\), with a separate description for alternating outputs.

For odd symmetric matrices every functional is \(C\mapsto\operatorname{tr}(ZC)\) with \(Z\) symmetric. Off-diagonal coordinates occur twice in the trace pairing, and 2 is invertible. The induced quadratic on a single row is \(x^TZx\). For Hermitian matrices use \(\operatorname{tr}(ZC)\) with \(Z\) Hermitian. This trace lies in the fixed field. The diagonal pairs over that field, and each off-diagonal coordinate pairs by the nonsingular quadratic-extension trace. Thus this pairing is perfect, including when \(q\) is even. The resulting function is \(x^*Zx\).

In either case the sum over the \(a\) rows has a form matrix consisting of \(a\) copies of the test matrix. In particular its rank is \(ar\) when the row test has rank \(r\). In the Hermitian case taking conjugate transposes in the opposite order simply permutes the test set, preserving ranks. The intersection estimate (20) is applied to the image of this fixed repeated test. It is independent of how the random subspace is represented by equations.

For an alternating output in characteristic two, assign coefficients \(z_{kl}\) to the coordinates strictly above the diagonal. A single hyperbolic pair of row vectors contributes \(xy^T+yx^T\). Evaluating the functional gives \(x^TZy\) where \(Z\) is alternating with upper entries \(z_{kl}\). The rank is again the rank of a row test. This also explains why the dual space here has no extra diagonal coefficients. When the output is the full symmetric space in even characteristic there are extra coefficients and the trace pairing on symmetric matrices would miss them. We treat these separately below.

\paragraph{Normalization of the Fourier estimate.}
For a random variable on a finite additive space \(D\) write \(\rho(x)=|D|\Pr[T=x]\). Character orthogonality gives
\[
 |D|^{-1}\sum_x|\rho(x)-1|^2
 =\sum_{\chi\ne1}|\mathbb E\chi(T)|^2.
\]
Indeed the complete character sum on \(x-y\) is \(|D|\) if \(x=y\) and zero otherwise. This follows in the second case by multiplying the sum by a character nontrivial at \(x-y\). Applying Cauchy--Schwarz to the left gives the required total variation estimate with the factor \(1/2\). We use the same normalization in (38).

\subsection{Fourier estimates with the correct diagonal characters}

Now \(V=\operatorname{Mat}_{a,b}(K)\), \(v=ab\), and a rank-\(r\) test on the output \(b\)-form induces a form of rank \(ar\) on \(V\). This is tensoring the test with the nonsingular standard \(a\)-form.

Take \(c-d\) independent uniform vectors in \(E\), and form their \(b\)-Gram using any fixed nonsingular form on the \(c-d\) sample coordinates. The reference output is uniform symmetric, uniform Hermitian, or, for an alternating sample metric in characteristic two, uniform alternating. Diagonalize the sample metric, or split it into hyperbolic pairs. These invertible changes preserve independence and uniformity on \(E^{c-d}\).

For an odd-characteristic quadratic form of rank \(s\), its normalized Gauss sum has magnitude \(q^{-s/2}\). Squaring the one-dimensional sum and changing variables to \(x-y,x+y\) proves this, and diagonalization gives the general case. For a Hermitian form of rank \(s\), the magnitude is \(q^{-s}\) since in dimension one norm fibers give \(1+(q+1)\sum_{t\ne0}\psi(t)=-q\). For a hyperbolic sample pair, averaging first in one vector gives the indicator of the kernel of the test, hence \(q^{-s}\).

It follows from (21) that the squared Fourier coefficient at a rank-\(r\) test is at most
\[
 q^{-(c-d)\max(ar-2u,0)}
 \quad\hbox{or}\quad
 q^{-2(c-d)\max(ar-2u,0)}
 \tag{22}
\]
in the bilinear or unitary case respectively.

The numbers of tests of rank \(r\) are at most
\[
 4q^{br-r(r-1)/2},\quad
 4q^{br-r(r+1)/2},\quad
 4q^{2br-r^2}
 \tag{23}
\]
for symmetric, alternating, and Hermitian forms. Choose the radical and then a form on the quotient to obtain these counts.

In characteristic two, a character of symmetric matrices instead corresponds to
\[
 Q_z(x)=\sum_i\alpha_i x_i^2+\sum_{i<j}\beta_{ij}x_ix_j.
\]
Its polar matrix is alternating, of even rank \(r\). Differencing shows that the Gauss sum is zero unless the character is trivial on the polar radical. If nonzero its squared magnitude is \(q^{-r}\). For each fixed polar matrix, exactly \(q^r\) diagonal completions meet this condition on the full space because prescribing the linear functional on its \((b-r)\)-dimensional radical imposes \(b-r\) independent conditions.

On \(V=\operatorname{Mat}_{a,b}(K)\) the polar radical is \(a\) copies of that radical. The map from the \(b\) diagonal coefficients to functionals on this radical still has rank \(b-r\), because one row alone can vary freely. Intersecting with a codimension-\(d\) subspace loses at most \(d\) independent conditions. Thus at most \(q^{r+d}\) diagonal completions can survive restriction to \(E\). This bounds their contribution by the first expression of (23) times the extra factor \(q^d\). The necessary condition on the original radical suffices for this upper bound. The radical of the restricted polar form can impose further conditions.

For \(r=0\), a nontrivial character is a square of a nonzero linear functional on \(V\). Its Fourier coefficient is zero unless that functional belongs to \(L\). The map from the \(b\) diagonal parameters is injective. A fixed nonzero vector belongs to uniform \(L\) with probability
\[
 \frac{q^d-1}{q^{ab}-1}\le2q^{d-ab}.
\]
The entire averaged squared contribution from these characters is therefore at most
\[
 2q^{d-(a-1)b}.
 \tag{24}
\]
For an alternating sample metric there are no diagonal characters. The reference space is alternating, not all symmetric matrices.

\subsection{The exponent which makes the estimate uniform}

Assume \(b\ge8\), \(0\le d\le b/64\), and \(a\ge2\). The exponent after (20), (22), and the symmetric count in (23) is
\[
 \Phi=u(ab-ar-d+u)+(b-d)\max(ar-2u,0)-br+\frac{r(r-1)}2.
\]
For every \(1\le r\le b\) and every feasible \(u\),
\[
 \Phi\ge br/4.
 \tag{25}
\]
If \(2u\le ar\), expand it as
\[
 br-2dr+\frac{r(r-1)}2+u(d-2r)+u^2
 +(a-2)\{r(b-d)+u(b-r)\}.
\]
The last term is nonnegative. If \(2r\le d\), the \(u\)-terms are nonnegative and \(br-2dr\ge(31/32)br\). Otherwise completing the square gives
\[
 \Phi\ge br-dr-r^2/2-r/2-d^2/4
 \ge br/2-3dr/2-r/2\ge br/4.
\]
Here \(d<2r\), \(r\le b\), \(d\le b/64\), and \(b\ge8\) justify the successive inequalities.

If \(2u\ge ar\), the difference from the boundary value at \(u=ar/2\) is
\((u-ar/2)(ab-d+u-ar/2)\ge0\).
The boundary value exceeds its \(a=2\) value by
\[
 (a-2)r\{(a+2)(2b-r)-2d\}/4\ge0.
\]
At \(a=2\) it is \(br-r^2/2-dr-r/2\ge br/4\). This proves (25).

For Hermitian forms the exponent is at least \(2\Phi\). For alternating tests it is stronger than \(\Phi\). In the characteristic-two symmetric case \(r\ge2\) when positive, and
\[
 \Phi-d\ge br/5,
\]
which pays for the diagonal-completion factor.

Sum over at most \(d+1\le b+1\) intersection dimensions and then sum the geometric rank bounds. Parseval gives the squared \(L^2\) distance from uniform as the sum of squared nontrivial Fourier coefficients. The total variation distance is at most half the square root of that sum. Jensen's inequality, (24), and (25) therefore give an absolute \(C_1\) such that
\[
 \mathbb E_E\,\operatorname{TV}
 \bigl(\operatorname{Law}(T\mid E),\operatorname{Unif}(\mathcal T)\bigr)
 \le C_1\sqrt b\,q^{-b/16}.
 \tag{26}
\]
For example the odd-characteristic positive-rank squared sum is bounded by an absolute multiple of \((d+1)q^{-b/4}\). All other cases give at least as much room as the displayed weakened estimate.

This is an \emph{averaged} statement over uniform codimension-\(d\) subspaces. It makes no claim that every such subspace mixes or that its associated anchor is independent of it.

\section{Ordinary symmetric and Hermitian spectral blocks}
The next result is proved here for precisely the ensembles needed by the two group actions.

\textbf{Spectral claim.} Let \(n\ge b\). In either the uniform symmetric self-adjoint ensemble on the standard \(n\)-space, including characteristic two, or the uniform Hermitian self-adjoint ensemble, except with probability
\[
 C_2(1+\log b)^2/b
 \tag{27}
\]
there is a nonzero simple primary block of dimension
\[
 \begin{gathered}D\le d\le L,\qquad
 D=\max(256,\lceil2048\log_2 b\rceil),\\
 L=\lfloor b/(128k)\rfloor,\quad
 k=2\lceil4\log b\rceil.\end{gathered}
 \tag{28}
\]
For small \(b\) where the interval is empty, increase \(C_2\) so the bound is at least one. The claim then remains valid as an exceptional-probability statement.

\subsection{Counting ingredients and their uniform constants}

We use the classical orders for symplectic, unitary and odd-field orthogonal groups \cite{Taylor}. The even-field bilinear case also follows directly from the marked extension count in Section 12. In a common normalization these orders are
\[
\begin{aligned}
 |\operatorname{Sp}_{2m}(q)|
 &=q^{m(2m+1)}\prod_{i=1}^m(1-q^{-2i}),\\
 |U_n(q)|&=q^{n^2}\prod_{i=1}^n(1-(-1)^iq^{-i}),\\
 |O_I(n,q)|&=q^{n(n-1)/2}
       \prod_{i=1}^{\lfloor(n-1)/2\rfloor}(1-q^{-2i})
       &&(q\text{ even}),\\
 |O_{2m+1}(q)|&=2q^{m(2m+1)}\prod_{i=1}^m(1-q^{-2i})
       &&(q\text{ odd}),\\
 |O_{2m}^{\epsilon}(q)|&=
 2q^{m(2m-1)}(1-\epsilon q^{-m})
       \prod_{i=1}^{m-1}(1-q^{-2i})
       &&(q\text{ odd}).
\end{aligned}
 \tag{29}
\]
Zero-dimensional groups have order one. These formulas can be derived by counting successive hyperbolic pairs and their orthogonal complements. In the nonalternating even-characteristic case, fix the canonical vector. In odd dimension the group is \(\operatorname{Sp}_{n-1}(q)\). In even dimension its order is \(q^{n-1}|\operatorname{Sp}_{n-2}(q)|\). This also explains why this is not the order of a characteristic-two quadratic orthogonal group.

All normalized products are bounded above and below by positive absolute constants. For example the symplectic product is at least \(1-\sum_{i\ge1}q^{-2i}\ge2/3\). Ratios at dimensions \(n\ge m\) differ from one by at most \(Cq^{-(m-1)/2}\), after canceling the leading powers and the common factor two in positive-dimensional odd orthogonal groups. This follows by bounding tails with their geometric sums and the even-dimensional factor \(1-\epsilon q^{-m/2}\).

We will also use these isotropic-subspace bounds for \(d\le n/2\), given by
\[
\begin{array}{ll}
 Cq^{d(n-d)-d(d+1)/2}
   &\text{odd symmetric},\\
 4q^{d(n-d)-d(d-1)/2}
   &\text{any symmetric, sufficient in characteristic two},\\
 Cq^{2d(n-d)-d^2}
   &\text{Hermitian}.
\end{array}
 \tag{30}
\]
For the middle bound choose an ordered isotropic basis, allowing at most \(q^{n-i}\) choices for its next vector after \(i\) choices, and divide by \(|\mathrm{GL}_d(q)|\). The sharper first and third bounds follow by counting isotropic vectors in each perpendicular quotient. Explicitly, the number of zeros in a nonsingular odd symmetric \(N\)-space is \(q^{N-1}\) for odd \(N\), and \(q^{N-1}+\epsilon(q-1)q^{N/2-1}\) for even \(N\). The number of nonzero isotropic vectors in a Hermitian \(N\)-space is
\[
 (q^N-(-1)^N)(q^{N-1}-(-1)^{N-1}).
\]
The former follows by the same one-dimensional quadratic character sums used in Section 6, and the latter by adding one norm coordinate recursively. At stage \(i\), lift these vectors from dimension \(n-2i\), with \(q^i\) or \(q^{2i}\) lifts respectively, and divide the resulting product by the number of ordered bases. The leading exponents are (30). The remaining factors have a uniform upper bound because their logarithms are bounded by the geometric sum of \(q^{-N/2+1}\) or \(q^{-N+1}\) along \(N=n,n-2,\ldots\). The bounded last one or two factors can be absorbed in \(C\). This avoids a spurious \(2^d\) factor.

\subsection{Occurrence of any multiplicity}

For any monic irreducible \(h\in\mathbb F_q[x]\) of degree \(d\ge2\), the probability of occurrence, including repeated occurrence, is at most
\[
 C_3q^{-d}.
 \tag{31}
\]

First consider symmetric spaces. A minimal \(h\)-submodule has dimension \(d\). Its radical is invariant, so simplicity makes the restriction either nonsingular or identically zero. In the nonsingular case identify it with \(E=\mathbb F_{q^d}\) with \(S\) multiplication by a specified root of \(h\). Its form is
\[
 B(u,v)=\operatorname{Tr}_{E/\mathbb F_q}(cuv),\qquad c\ne0.
 \tag{32}
\]
This follows by trace duality and the self-adjointness relation \(B(au,v)=B(u,av)\) for \(a\in E\). Trace duality is nondegenerate even if the characteristic divides \(d\). No division by \(d\) occurs.

In odd characteristic, \(c\) has two equivalence classes under multiplication by squares, one for each form type, and the isometry centralizer has order two. In characteristic two it has one class, its form is nonalternating, and the isometry centralizer is trivial. Indeed an \(E\)-linear map is multiplication by \(z\), and preservation is exactly \(z^2=1\).

Count nonsingular subspaces by orthogonal decomposition and (29). Once an invariant nonsingular subspace is fixed, a self-adjoint operator is block diagonal. The complementary operator is free. Multiplying decomposition counts, block orbit counts, and complementary operator-space size, then dividing by the total operator-space size, gives at most \(Cq^{-d}\). Concretely the leading exponent in the group quotient is \(nd-(d^2+d)/2\), whereas the loss from the symmetric operator-space sizes is \(nd-(d^2-d)/2\). The difference is \(-d\). Small block group orders cancel against their orbit numerators. In characteristic two an alternating complement uses its symplectic order instead and contributes at most \(Cq^{-n}\le Cq^{-d}\). Counting pairs consisting of an operator and an invariant subspace only overcounts occurrence, which is harmless.

For an isotropic \(d\)-space, preservation by a uniform symmetric self-adjoint operator has codimension
\[
 d(n-d)-d(d-1)/2
\]
in the symmetric form space. Conditional on preservation, its restriction is uniform in \(\operatorname{Mat}_d(\mathbb F_q)\). To verify surjectivity, prescribe any map on the isotropic subspace. Its self-adjointness constraints there are zero, and extend the corresponding partially specified symmetric matrix. All fibers have equal size.
The probability that a uniform restriction has characteristic polynomial \(h\) is
\[
 \frac{|\mathrm{GL}_d(q)|}{(q^d-1)q^{d^2}}\le2q^{-d},
\]
because the irreducible companion orbit has centralizer \(E^\times\). Combine this with (30). It is \(O(q^{-2d})\) in odd characteristic and \(O(q^{-d})\) using the robust characteristic-two bound. The latter weaker bound is enough for (31).

For Hermitian spaces, if \(d\) is odd, \(h\) remains irreducible over \(K=\mathbb F_{q^2}\). A nonsingular block is one-dimensional over \(\mathbb F_{q^{2d}}\) with its trace Hermitian form. Its centralizer has size \(q^d+1\). Its count is therefore \(O(q^{-d})\). An isotropic \(d\)-space has preservation codimension \(2d(n-d)-d^2\) over \(\mathbb F_q\). The Hermitian bound in (30) cancels this exponent, and the restriction probability is \(O(q^{-2d})\).

If \(d=2e\), then \(h=g\bar g\) over \(K\), where \(g\) has degree \(e\) and \(g\ne\bar g\). A minimal \(g\)-submodule is totally isotropic because a nonsingular restriction would be Hermitian self-adjoint and its characteristic polynomial would equal its coefficient conjugate, contradicting \(g\ne\bar g\). The same isotropic count and restriction argument, now for dimension \(e\), gives \(O(q^{-2e})=O(q^{-d})\). This proves (31) in both parities.

\subsection{Exact simple block structure and joint counts}

Here primary spaces are indexed by irreducibles over the fixed field. In particular, in the Hermitian case we combine conjugate factors over \(K\). For a self-adjoint operator the resulting distinct primary spaces are perpendicular by B\'ezout for the coprime fixed-field annihilators, since these polynomials move across the form unchanged. Their direct sum is the whole nonsingular space, so every primary summand is nonsingular. CRT gives its projector as a polynomial of degree less than \(n\).

A simple characteristic factor \(h\) gives a block of dimension \(d\). In the Hermitian case the characteristic polynomial is in \(\mathbb F_q[x]\), since taking star conjugates its coefficients but leaves the polynomial unchanged. If \(h\) has even degree its two \(K\)-primary spaces are paired by the form, and their combined \(K\)-dimension is \(d\). The projector for the combined block has coefficients in \(\mathbb F_q\). Its centralizer has order \(q^d-1\). Freely choose multiplication on one isotropic field line, and the form forces the inverse conjugate on the other. The odd-degree Hermitian centralizer was \(q^d+1\).

Let \(\mathcal H\) be all irreducibles of degrees \(D\) through \(L\), and let \(Z_h\) indicate simple occurrence. Set
\[
 w_h=q^{-d}\quad\text{(symmetric)},\qquad
 w_h=(q^d-(-1)^d)^{-1}\quad\text{(Hermitian)}.
 \tag{33}
\]
For distinct \(h_1,\ldots,h_j\), total degree \(s\), their labeled primary spaces and their complement are uniquely determined. Count orthogonal decompositions, put the fixed simple operator on each block using its orbit divided by its centralizer, and put an operator avoiding those factors on the complement.

In odd characteristic there are two choices of type for each symmetric block, and a factor \(1/2\) from each centralizer. The \(2^j\) choices cancel \(2^{-j}\). The ambient type determines the complement type. Thus the joint probability is \(\prod_iw_{h_i}\) times a weighted average of normalized group-order ratios times the corresponding complement-avoidance probabilities.

In characteristic two the term with nonalternating complement is exactly
\[
 \left(\prod_iq^{-d_i}\right)\frac{\kappa_n}{\kappa_{n-s}}
 \Pr[\text{complement avoids }h_i],
 \quad
 \kappa_t=\prod_{i=1}^{\lfloor(t-1)/2\rfloor}(1-q^{-2i}).
 \tag{34}
\]
There can also be an alternating complement. Its contribution, relative to \(\prod_iq^{-d_i}\), is at most \(Cq^{-(n-s)}\), by comparing its symplectic group order with the nonalternating order in (29). Its avoidance probability is at most one. No spectral theorem for that different ensemble is required.

In the Hermitian case the formula is exactly \(\prod_iw_{h_i}\) times the ratio of the normalized unitary group orders at \(n,n-s\), times complement avoidance. This follows because the group-order and Hermitian operator-space leading powers cancel, leaving the stated small centralizers.

If \(j\le k\), \(kL\le n/16\), and \(n-kL>0\), equations (29), (31), and the union bound on the complement give
\[
 \left|\Pr[Z_{h_i}=1\text{ for all }i]-\prod_iw_{h_i}\right|
 \le\varepsilon\prod_iw_{h_i},
 \quad
 \varepsilon=C_4kq^{-D}
             +C_4q^{-(n-kL-1)/2}.
 \tag{35}
\]
This is a joint-moment estimate, not an independence assertion.

\subsection{Finite sieve and its errors}

Put \(Z=\sum_h Z_h\), \(\mu=\sum_h w_h\), and let \(e_j(w)\) be the elementary symmetric sum of degree \(j\). Summing (35) over all \(j\)-subsets gives
\[
 |\mathbb E\binom Zj-e_j(w)|\le\varepsilon e_j(w).
\]
For even \(k\), finite Bonferroni and comparison with independent Bernoulli variables of means \(w_h\) give
\[
 \Pr[Z=0]\le e^{-\mu}
       +\frac{\mu^{k+1}}{(k+1)!}
       +\varepsilon e^\mu.
 \tag{36}
\]
For an explicit verification of the remainder, for each integer \(z>0\),
\(\sum_{j=0}^k(-1)^j\binom zj=\binom{z-1}k\).
Its excess over the zero-event indicator is bounded by \(\binom z{k+1}\). Apply this identity to the auxiliary independent sum, whose factorial moments are \(e_j(w)\). Then use \(e_j(w)\le\mu^j/j!\), \(\prod_h(1-w_h)\le e^{-\mu}\), and \(\sum_j e_j(w)\le e^\mu\). The auxiliary comparison introduces no assumption about independence of the actual factors.

The irreducible count \(I_q(d)\) obeys
\[
 q^d=\sum_{e\mid d}eI_q(e),\qquad
 q^d/d-\tfrac12q^{d/2}\le I_q(d)\le q^d/d.
\]
Indeed every proper divisor is at most \(d/2\), there are at most \(d/2\) such divisors, and \(eI_q(e)\le q^e\). Hence (33), whose unitary correction is bounded by \(Cq^{-2d}\), yields
\[
 \log((L+1)/D)-C_5\le\mu\le\log L+C_5.
 \tag{37}
\]
The error sums \(\sum_{d\ge D}q^{-d/2}\) and \(\sum_{d\ge D}q^{-d}/d\) are bounded by absolute constants.

Choose (28). For all sufficiently large \(b\), \(D\le L\), \(kL\le b/128\le n/128\), \(k\ge8\log b\), and \(\mu\le(5/4)\log b\), after increasing the fixed starting threshold if necessary. The three terms satisfy the following bounds.

\par\noindent\(\bullet\) \(e^{-\mu}\le C D/(L+1)\le C(1+\log b)^2/b\).
\par\noindent\(\bullet\) \(\mu^{k+1}/(k+1)!\le(e\mu/(k+1))^{k+1}\le b^{-5}\).
\par\noindent\(\bullet\) \(q^{-D}\le b^{-2048}\), while \(q^{-(n-kL-1)/2}\) decreases exponentially in \(b\), so \(\varepsilon e^\mu\le Cb^{-5}\).

These prove (27). The constants are absolute by the product bounds and geometric series. All selected factors have degree at least two, so none is \(x\). Their blocks are invertible.

\section{Transfer to actual tensor Grams}
The middle Gram need not be close to uniform, especially for square flattenings. Bounded \(L^2\) density is sufficient.

Let \(X\) be uniform \(N\times M\), \(M\ge N\), and let \(\rho\) be the density of \(XX^*\) relative to uniform symmetric or Hermitian forms. Parseval gives
\[
 \mathbb E_{\rm unif}\rho^2
 =\sum_\chi|\mathbb E\chi(XX^*)|^2.
 \tag{38}
\]
In odd characteristic a rank-\(r\) symmetric test has squared Fourier coefficient \(q^{-Mr}\). By (23), the positive-rank contribution is at most
\[
 4\sum_{r\ge1}q^{-(M-N)r-r(r-1)/2}.
\]
For Hermitian tests it is at most \(4\sum_{r\ge1}q^{-2(M-N)r-r^2}\). In characteristic two only \(q^r\) diagonal completions survive at positive polar rank, by Section 6 with \(d=0\), so the contribution is at most
\[
 4\sum_{\substack{r\ge2\\r\ {\rm even}}}
 q^{-(M-N)r-r(r-1)/2}.
\]
Nonzero polar-rank-zero characters vanish because they are nontrivial linear characters after applying inverse Frobenius. All three series are uniformly bounded even at \(M=N\). Thus an absolute \(C_6\) satisfies
\[
 \mathbb E_{\rm unif}\rho^2\le C_6.
 \tag{39}
\]
Cauchy--Schwarz transfers a uniform exceptional probability \(\delta\) to at most \(\sqrt{C_6\delta}\) under the Gram law.

Apply this with \(N=\min(c,ab)\), \(M=\max(c,ab)\), so \(N\ge b\). If \(c\le ab\), use \(S=FF^*\). Otherwise use the opposite Gram \(F^*F\), whose matrix \(F^*\) is still uniform. Both formed spaces are standard symmetric or standard Hermitian. No alternating spectral ensemble is introduced.

Sylvester's identity gives
\[
 x^{ab}\det(xI_c-FF^*)=x^c\det(xI_{ab}-F^*F).
 \tag{40}
\]
Thus all nonzero primary factors agree with multiplicity. Also \(SF=F(F^*F)\). On an invertible primary block of the opposite Gram, \(F\) is injective since \(Fv=0\) would imply \(F^*Fv=0\). Equality of primary dimensions makes it an isomorphism onto the middle primary block. That block is nonsingular by primary orthogonality.

Equations (27), (39), and (40) show that, except with probability
\[
 C_7(1+\log b)/\sqrt b,
 \tag{41}
\]
the actual middle operator has a nonsingular invertible primary block \(W\) of dimension \(D\le d\le L\). Its projector is a polynomial in \(S\) of degree below \(c\). In the Hermitian case its coefficients can be taken in the fixed field.

The slices on this block are independent. In coordinates adapted to \(W\perp W^\perp\), its restricted operator is \(MM^*J_W\), where \(M\) is the \(d\times ab\) slice matrix and \(J_W\) is nonsingular. Invertibility forces \(\operatorname{rank}M=d\).

\section{Generation without selection bias}
Fix a nonsingular \(d\)-space \(W\) in the middle space before sampling. In an adapted basis with Gram blocks \(J_W,J_{W^\perp}\), the raw tensor coordinates remain independent uniform field elements. Write its slice matrices as \(M\in K^{d\times ab}\) and \(N\in K^{(c-d)\times ab}\). The middle operator becomes
\[
 \begin{pmatrix}M\\N\end{pmatrix}
 \begin{pmatrix}M\\N\end{pmatrix}^{*}
 \begin{pmatrix}J_W&0\\0&J_{W^\perp}\end{pmatrix}.
\]
Hence \(S(W)\subseteq W\) is precisely \(NM^*=0\). If \(M\) has row rank \(d\), each row of \(N\) must lie in \(E=(\operatorname{rowspan}M)^\perp\), and
\[
 \Pr[S(W)\subseteq W\mid M]=Q^{-d(c-d)},\qquad Q=|K|.
 \tag{42}
\]
Conditioned on this event and \(M\), the rows of \(N\) are independent uniform in \(E\).

Let \(H_W\) be the contribution of the \(W\)-coordinates to \(R_0\), using the form \(J_W\) in the contraction, and \(T_W\) the complementary contribution. Then \(R_0=H_W+T_W\). Unconditionally \(H_W\) is a \(b\)-dimensional Gram with \(ad\) independent columns and a nonsingular column form, the tensor product of the \(a\)- and \(W\)-forms with the appropriate conjugations. The complementary Gram uses \(J_{W^\perp}\).

If \(J_{W^\perp}\) is alternating in characteristic two, the comparison distribution for \(T_W\) is uniform alternating. Section 5's strengthened anchor is essential because the residual anchor shift need not be alternating.

Given full-rank \(M\), replace the conditional distribution of \(T_W\) by an independent uniform operator in its form space. The error for any event is bounded by the total variation distance in (26). Averaging over full-rank \(M\) gives (26), since its row span, and hence \(E\), is uniform.

For the replacement distribution the failure event is \(K[H_W,H_W+T_W]\ne\operatorname{Mat}_b(K)\), equivalently \(K[H_W,T_W]\ne\operatorname{Mat}_b(K)\). Its integral restricted to full-rank \(M\), with the original unconditional weights, is no greater than its unrestricted nonnegative integral. Split the anchor's column form and apply (17). Therefore
\[
\begin{split}
 &\Pr[\operatorname{rank}M=d,\ S(W)\subseteq W,\
       K[H_W,R_0]\ne\operatorname{Mat}_b(K)]\\
 &\quad\le Q^{-d(c-d)}
 \left(640q^{-r/128}+C_1\sqrt b\,q^{-b/16}\right).
\end{split}
 \tag{43}
\]
This uses no independence between \(H_W\) and \(E\), which depend on the same \(M\). Only the replacement uniform operator is independent.

For \(d\ge D\), \(a\ge2\), and sufficiently large \(b\), (19) permits \(r\ge2D-4\) with \(256\le r\le b/2\). Hence
\[
 640q^{-r/128}\le Cb^{-32}\le Cb^{-16}.
 \tag{44}
\]
At most \(4Q^{d(c-d)}\) subspaces have dimension \(d\), so certainly no more nonsingular ones. Sum (43) over every fixed such subspace and all \(d\in[D,L]\). The large factors cancel, giving
\[
 \Pr[\text{some such block fails}]
 \le C_8b\left(b^{-16}+\sqrt b\,q^{-b/16}\right).
 \tag{45}
\]

On spectral success, Section 8 supplies at least one eligible \(W\) with independent slices. If its projector is \(p(S)=\sum_{t<c}p_tS^t\), then
\[
 H_W=\sum_{t<c}p_tR_t.
 \tag{46}
\]
To check this without assuming an orthonormal adapted basis, contraction in (4) acquires the matrix \(\overline{J_W\oplus J_{W^\perp}}\) after the basis change. The projector becomes \(\operatorname{diag}(I,0)\), removing precisely the complementary terms. In the Hermitian case \(p_t\) is fixed by conjugation. This proves (46).

Because \(R_0=H_W+T_W\), successful generation by \(H_W,R_0\) implies generation by the full list \(R_t\). Failure of that list therefore implies spectral failure or one of the bad fixed-block events already summed. Equations (41) and (45) give
\[
 \Pr[K[R_t]\ne\operatorname{Mat}_b(K)]
 \le C_9(1+\log b)/\sqrt b.
 \tag{47}
\]
The extra terms from (45) are smaller for large \(b\). Enlarge the absolute constant to cover finitely many smaller sizes. A final union bound with (16) proves (1). Taking the minimum with one is legitimate since it is a probability.

We first fixed a subspace, proved (43), summed over all subspaces, then used spectral existence. Selecting a block from the tensor before invoking the uniform anchor law would not justify this argument.

\section{A bounded median and an unbounded field}

The preceding estimates allow us to take a fixed threshold for the median dimension. A direct search through all \(a\)- and \(b\)-isometries below the threshold would still depend polynomially on \(q\) itself. We give a different argument. Its constants make it a qualitative complexity result.

\begin{theorem}\label{small}
For each fixed \(h\), equivalence in every format \(1\le a\le b\le h\), \(c\ge b\), is decidable deterministically in polynomial bit time in the input size. There is no exception for singular flattenings.
\end{theorem}

\subsection{Eliminating the long isometry}

Use the middle flattenings \(F,D\) of source and target. Write \(s=ab\). Introduce variables for \(P,R\), impose their isometry equations, and set
\[
 L=(P\otimes R)^T,\qquad H=FL.
\]
We seek an ambient isometry carrying \(H\) to \(D\). For odd orthogonal and for unitary spaces the conditions are
\[
 L^*F^*FL=D^*D,\qquad \ker(FL)=\ker D.
\]
The Gram equation ensures agreement on all pairings and the kernel condition handles the linear relations. In characteristic-two bilinear spaces augment the two matrices by the canonical vector \(e\) of Section 3.4. Equivalently replace \(F,D,L\) throughout these two conditions by
\[
 [F\mid e],\quad [D\mid e],\quad \operatorname{diag}(L,1).
\]
Since the extra vector is included on both sides, the marked extension argument applies. One may impose the entire augmented Gram equation even though some entries are redundant.

Denote the resulting matrices by \(F',D',L'\). The number \(s'\) of columns of \(F'\) is at most \(h^2+1\). Compute bases of the two kernels of \(F',D'\) by elimination. Unequal dimensions reject the input. If the dimensions agree, impose for each basis vector \(v\) of \(\ker D'\) the condition
\[
 L'v\in\ker F'.
\]
This is a bounded list of scalar equations once we use a basis of the annihilator of \(\ker F'\). Since \(L'\) is invertible, the inclusion implies equality. In particular the number of constraints is independent of \(c\). The only computations involving an unbounded row dimension so far have been Gram formation and elimination.

For the unitary problem, all coordinates must be expressed over the fixed field to keep the degrees bounded. Compute the kernel of the prime-field linear map \(x\mapsto x^q-x\) and choose a vector \(\theta\) outside it from the given prime-field basis. Every element of \(K\) then has unique coordinates in \(1,\theta\) over the kernel. Solving for the coordinates is prime-field linear algebra using the computed kernel basis and its product with \(\theta\). In these coordinates conjugation is linear and multiplication bilinear. The same procedure gives the constants for products and conjugates needed in the equations. The fixed field need only be represented as this subfield for arithmetic.

The isometry equations and the compressed tests therefore define a closed affine set over \(\mathbb F_q\) with numbers of variables and equations, and degrees, bounded in terms of \(h\) only. In particular even the Gram equation involving \(L'\) has degree at most four. Its rational points are precisely the admissible pairs in fixed-field coordinates. We now prove the required bit complexity of deciding whether such a point exists.

\subsection{A finite-field decision lemma}

\begin{lemma}\label{finite}
Fix bounds on \(N,m,D\). Given \(m\) polynomials of degrees at most \(D\) in \(N\) variables over a presented finite field \(\mathbb F_q\), existence of a simultaneous zero in \(\mathbb F_q^N\) can be decided deterministically with a number of bit operations polynomial in \(1+\log q\).
\end{lemma}

We include the details because a procedure using generic factorization over the input field would introduce a separate algorithmic hypothesis. Our use of algebraic closure is limited to formulas of bounded complexity. The one unbounded exponent, the size of the field, will appear only in modular exponentiation in bounded-dimensional algebras.

Let \(k\) be an algebraic closure. All component statements below concern reduced closed subsets of \(k^N\). A bounded formula has bounded numbers of variables, symbols, and polynomial degrees, in terms only of the initial three bounds. Coefficients may be parameters. The bounds arising below can be composed a fixed number of times, however large the resulting integers are.

\subsubsection{Elimination with bounded formulas}

For clarity, one-variable existential elimination over \(k\) can be implemented as follows. Expand into disjunctive normal form and combine the inequations in one conjunction into \(g(t)\ne0\) by multiplying. An empty list gives \(g=1\). Branch on coefficients to determine the exact degrees of the equations \(f_i(t)=0\) and of \(g\). If \(g\) is zero there is no solution. If all equations vanish identically, a nonzero \(g\) suffices because \(k\) is infinite.

Otherwise compute a monic greatest common divisor \(f\) of the nonzero equations. Polynomial division here is symbolic with case distinctions on leading coefficients. Denominators are cleared on the branch where they are known nonzero. A constant \(f\) gives the empty set. For \(e=\deg f>0\), the test is
\[
 f\nmid g^e .
\]
Indeed every root of \(f\) has multiplicity at most \(e\), so the contrary divisibility is equivalent to the vanishing of \(g\) on the whole root set. This argument includes inseparable specializations. Each remainder step decreases a bounded degree. Thus the complete case tree has bounded size and the divisibility test uses bounded-degree operations on the parameters. Universal quantifiers follow by complementation. Successive elimination proves the bounded assertion uniformly in the characteristic.

In particular, when all parameters have been supplied from the ground field, a closed sentence over \(k\) can be evaluated using boundedly many ground-field operations. We use the same observation with free variables to describe auxiliary closed sets by Boolean formulas. We never interpret quantification over \(k\) as quantification over the input field.

\subsubsection{Equations of controlled degree}

We need two elementary degree facts. The degree of a reducible set here is the sum of the projective degrees of the closures of its irreducible components, in all dimensions. Intersecting with one hypersurface of degree \(d\ge1\) increases this sum by at most a factor \(d\). Keep the contained components and apply the hypersurface case of B\'ezout to each remaining component \cite[Chapter I, Section 7]{Hart}. Passing to affine parts and deleting repetitions can only decrease the result. Constant equations can be disposed of first. In particular the original zero set has degree at most \(\max(1,D)^m\).

The same reasoning bounds the degree of a closed set specified by a bounded Boolean formula. After elimination and disjunctive expansion, each clause consists of a closed intersection minus a hypersurface. Its closure is the union of those components of the intersection which survive the deletion. Taking the union of these closures gives the specified closed set. The number of components is bounded as well, since each has positive integral degree.

Conversely a closed set of degree at most \(E\) admits set-theoretic defining equations of degree at most \(E\), allowing the constant equation for the empty set. Here is the separation argument. For an irreducible proper affine set \(Y\) of dimension \(d\), take a point \(z\) outside \(Y\). If \(Y\) is a hypersurface its defining equation suffices. In higher codimension project the projective closure from a linear center at infinity to \(\mathbb P^{d+1}\) so that the fiber through \(z\) misses the closure.

To see that the center exists, the directions of lines from \(z\) meeting the closure form a closed set of dimension at most \(d\) in the projective space of directions of dimension \(N-1\). This follows by projecting the projective closure from \(z\), a point off it. A general linear space of dimension \(N-d-2\) in this direction space misses that closed set, by the incidence dimension count. Use this space as center in the hyperplane at infinity. The projection is everywhere defined on the closure, and each fiber there is finite. A positive-dimensional projective subvariety in the linear fiber would meet the center, which is a hyperplane of that fiber.

The image is therefore a closed hypersurface, and its degree is at most \(\deg Y\). Indeed intersect with a general line in the target and pull back the defining \(d\) hyperplanes of the line. Each distinct image point accounts for at least one point in the intersection upstairs, whose length is bounded by the degree. A general line meets the reduced hypersurface transversally over the algebraically closed field. Pulling its equation back gives a polynomial vanishing on \(Y\) and nonzero at \(z\). For a union multiply one separator for each component. The sum degree convention gives the desired bound. Taking a basis of the vector space of all vanishing polynomials up to this degree gives a bounded number of equations. The whole ambient space uses the empty list.

\subsubsection{Naming the components without choosing points}

Let \(X\) be closed with a bounded formula and degree bound \(E\ge1\) obtained above. Order the \(M=\binom{N+E}{N}\) monomials of degree at most \(E\). Represent a closed subset \(Y\) cut out in these degrees by the unique reduced row echelon matrix whose row space is
\[
 I_{\le E}(Y)=\{u\in k^M:\ u\text{ vanishes on }Y\}.
\]
Use \(M\) rows with zero padding. Given a matrix \(U\), its row equations define \(Y_U\). The requirement that \(U\) be in reduced row echelon form and contain every polynomial of degree at most \(E\) vanishing on \(Y_U\) in its row space is a bounded formula. Quantify over coefficients, over points to test vanishing and over row combinations.

A bounded formula \(\Phi(U)\) describes exactly the matrices of the geometric irreducible components of \(X\). Impose this row test, nonemptiness, containment in \(X\), irreducibility, and maximality among irreducible subsets in this representation. To check irreducibility, note the change in degree bound. An arbitrary candidate \(Y_U\) has degree at most \(E^M\). If it is reducible, partition its components into two nonempty parts. Each union admits defining equations of degrees at most \(E^M\) by separation. Thus reducibility is expressed by existence of two proper closed subsets in this larger format whose union equals \(Y_U\). Equality, properness and containment are pointwise bounded formulas over \(k\).

Maximality can return to degree \(E\), since every irreducible subset of \(X\) lies in an actual component, and these have degree at most \(E\). In particular \(\Phi\) has at most \(E\) solutions. Raising the entries of a solution to the \(q\)-th power gives the canonical matrix of the Frobenius translate, since reduced echelon form is preserved and the monomial ordering is fixed.

\subsubsection{Testing Frobenius on the labels}

Test emptiness of \(\Phi\) over \(k\) first. If it is empty, so is \(X\). Otherwise project its solution set to each coordinate using elimination. Each projection is finite and nonempty. From its one-variable Boolean formula form the product \(g_i\) of all nonconstant polynomials appearing in the tests after specialization and deletion of zero polynomials. The projection lies in the zero set of \(g_i\). Outside this zero set all tests are constant, and a true value there would make the projection infinite.

Compute \(r_i(t)=t^q\bmod g_i(t)\) by repeated squaring. Each \(g_i\) has bounded degree and need not be squarefree. Test over \(k\) the sentence
\[
 \exists U\quad \Phi(U)\ \wedge\
 \bigwedge_i r_i(U_i)=U_i .
\]
Now the formula has bounded degrees. A true value means that an individual geometric component is defined over \(\mathbb F_q\), because its canonical row matrix then has all entries in the ground field. Conversely a Frobenius-stable component gives exactly such a label. A noncanonical generating list might have infinitely many choices and the projection argument would then be invalid.

There is a computable constant depending just on the bounds such that, for \(q\) above it, a stable component has a rational point. In dimension zero this follows from stability of the single geometric point. In dimension \(d>0\) apply the affine Lang--Weil estimate \cite{LW,CM} to the geometrically irreducible component of bounded degree. The needed estimate is
\[
 \big|\,|Y(\mathbb F_q)|-q^d\,\big|
 \le C(N,E)q^{d-1/2}
\]
for \(q\) beyond a bound depending on \(N,E\). Taking \(q>C(N,E)^2\) in addition suffices. This concerns the component itself, with its ground-field equations, so no smoothness or equidimensionality assumption on \(X\) is involved.

\subsubsection{Descending the dimension}

If no component is stable, replace \(X\) by
\[
 X'=\bigcup_{Y\ne Z}Y\cap Z
\]
over distinct components of \(X\). A rational point belongs to a component and to its distinct Frobenius translate, so \(X'\) has exactly the same rational points. The new set is closed and has strictly smaller dimension if nonempty. It has a bounded formula over the ground field obtained by quantifying two distinct labels satisfying \(\Phi\) and requiring membership in both sets of row equations. There is no need to construct the components over extension fields.

Repeat. There are at most \(N+1\) nonempty stages. The successive bounds, including the thresholds in the point estimate, can all be computed before the input coefficients are known. Below their maximum, enumerate the original space, a bounded operation. Above that maximum the only operations with unbounded repetition in the geometric test are modular powers with \(O(\log q)\) multiplications. Arithmetic in the field presentation has polynomial bit cost. This proves Lemma~\ref{finite} and hence Theorem~\ref{small}.

\subsection{Why a dimension descent is necessary}

For an odd field choose a nonsquare \(d\) and consider \(x^2-dy^2=0\). The two geometric lines are conjugate. Neither component is stable, yet their intersection is the rational origin. The first descent recovers this point. By contrast \(x^2-d=0\) in the affine plane has two parallel conjugate lines and the descent is empty. These examples distinguish the component test from a complete existence test.

The same lemma applies to fixed formats of other polynomial actions for which a long isometry can be removed by adjoining a bounded number of marked vectors. The reduction here uses exactly one such vector in even characteristic. It gives a decision procedure without prescribing a polynomial bound for constructing a rational point on the surviving component.

\section{A one-dimensional factor}

When \(a=1\) the first isometry is a scalar of norm one. Absorb it into either of the other two factors. Write \(X\) for the \(c\)-by-\(b\) array with entries \(A_{1jk}\), and \(Y\) for the target. Equivalence is exactly
\[
 Y=QXP^{-1}
\]
with \(Q,P\) isometries of the \(c\)- and \(b\)-spaces. Indeed the transpose of an isometry and its inverse are both isometries in our standard coordinates. Use the test
\[
 S=X^*X,\qquad f(t)=\det(tI-S),\qquad
 f(0)\ne0,\quad \gcd(f,f')=1. \tag{48}
\]
In the unitary case \(f\) belongs to \(\mathbb F_q[t]\), by taking adjoints. This is an invariant predicate. It is useful only in the matrix problem. In a tensor with two nontrivial small factors, passing to a single isometry of their tensor product would discard the condition of separating the factors.

\begin{theorem}\label{mat}
Test (48) admits deterministic polynomial bit-time decision against arbitrary targets. There are absolute \(\eta>0\) and \(b_1\) such that for all \(c\ge b\ge b_1\) and all fields the acceptance probability is at least \(\eta\).
\end{theorem}

\subsection{The cyclic module in coordinates}

Compute \(T=Y^*Y\) and reject unless its characteristic polynomial is \(f\). The problem first requires an isometry \(P\) satisfying \(PS=TP\). The map on the remaining space must carry the columns of \(X\) to those of \(YP\). Because both Gram matrices are nonsingular these columns are independent and span nonsingular spaces.

Let \(E=K[t]/f\). This is a product of finite fields, with an involution \(\sigma\) fixing \(t\) and acting by conjugation on \(K\). The characteristic polynomial is squarefree even over \(K\), since finite fields are perfect. Each irreducible factor of \(f\) occurs exactly once in the module of \(S\). Thus this module is free of rank one over \(E\). The same holds for \(T\). We recall how to obtain the coordinates without computing an irreducible factorization.

For a vector \(u\), compute its monic annihilator \(g\) by finding the first dependence in the list
\[
 u,\quad Su,\quad S^2u,\quad\ldots,\quad S^bu.
\]
The zero vector has annihilator 1. Suppose a second vector \(v\) has annihilator \(h\). Put \(d=\gcd(g,h)\). The annihilator of \(d(S)v\) is \(h/d\), coprime to \(g\) by squarefreeness. Therefore \(u+d(S)v\) has annihilator \(g(h/d)\). To verify this, the two cyclic spaces have zero intersection because their annihilators are coprime. A polynomial killing the sum must kill each summand and hence be divisible by both annihilators. The converse follows by multiplication.

Start with zero and process the standard basis vectors successively. The final annihilator is the least common multiple of all the basis annihilators, namely the minimal polynomial \(f\). The resulting vector and its first \(b-1\) iterates give a basis. This constructs \(E\)-linear identifications \(\phi_S,\phi_T:E\to K^b\) in polynomial time. Polynomial arithmetic, Gaussian elimination and characteristic polynomials here and below can use division-free determinant algorithms \cite{Berk}.

\subsection{The trace-form test}

For the pullback form \(B_S\), self-adjointness gives
\[
 B_S(x,y)=B_S(1,\sigma(x)y)
 =\operatorname{Tr}_{E/K}(c_S\sigma(x)y)
\]
for a unique \(c_S\in E\). The trace is the trace of the multiplication matrix. Its pairing is nonsingular by separability on each field component \cite{LN}. Thus \(c_S\) is obtained by solving one linear system, irrespective of divisibility of the dimension by the characteristic. The involution commutes with the trace up to conjugation. The symmetry of the form gives \(\sigma(c_S)=c_S\), and nonsingularity says that \(c_S\) is a unit. The analogous statements hold for \(c_T\).

Every invertible intertwiner is \(\phi_T m_z\phi_S^{-1}\), where \(m_z\) is multiplication by a unit of \(E\). Its isometry condition is
\[
 \sigma(z)z=c_S/c_T=:u. \tag{49}
\]
There are three cases. We give the separate decisions since the distinction between testing and producing \(z\) is important.

\paragraph{Odd orthogonal spaces.}
In this case (49) is a square test in a product of fields. Start with \(g=f\). For \(j=1,\dots,b\), compute
\[
 h_j=\gcd(g,t^{q^j}-t),\qquad g\leftarrow g/h_j.
\]
These polynomials group the irreducible factors by degree. An irreducible of degree \(e\) divides \(t^{q^j}-t\) exactly when \(e\mid j\), so the earlier removals leave exactly the degree \(j\) part. Skip constant \(h_j\). On all factors of \(h_j\) test at once that
\[
 u^{(q^j-1)/2}\equiv1\pmod{h_j}.
\]
Cyclicity of the multiplicative groups gives necessity and sufficiency. The modular powers have exponents with \(O(b\log q)\) bits. If all tests succeed, some isometric \(P\) exists. Any such \(P\) gives \((YP)^*YP=S\), so Witt extension in the \(c\)-space completes the equivalence. We never have to choose a square root in an odd field.

\paragraph{Even orthogonal spaces.}
The squaring map on the product of fields is bijective. Compute its unique inverse at \(u\) as a linear system over \(\mathbb F_2\). Indeed its matrix is obtained by squaring a prime-field basis of the quotient algebra, of size \(b\log_2 q\). This determines the unique \(P\). Test
\[
 \ker[X\mid e]=\ker[YP\mid e]
\]
with \(e\) the canonical vector in the \(c\)-space. Pairings with \(e\) are forced by self-pairings, so Section 3.4 proves necessity and sufficiency. A failed test cannot be repaired by a different isometry on the \(b\)-space.

\paragraph{Unitary spaces.}
For each degree \(j\) irreducible over \(\mathbb F_q\), the corresponding algebra is
\(\mathbb F_{q^j}\otimes_{\mathbb F_q}\mathbb F_{q^2}\).
When \(j\) is odd this is a field with quadratic involution over \(\mathbb F_{q^j}\). When \(j\) is even it is two copies of \(\mathbb F_{q^j}\) interchanged by the involution in compatible coordinates. These descriptions follow from the orbit lengths of roots under the square of Frobenius. In the first case the norm is onto by cyclicity. In the second case \((v,1)\) has norm \((v,v)\). Thus (49) always has a solution, and Witt extension completes the proof. In this case comparison of the characteristic polynomials was already decisive on the recognized domain.

\subsection{Counting the admissible polynomials}

The density problem is most restrictive for odd \(q\) and \(c=b\). Here \(\det(X^TX)\) must be a square. Counting only polynomials with one prescribed linear factor can lose a factor comparable to \(q\). We instead count the signed discrepancy exactly.

Let \(N_b\) denote the number of monic squarefree polynomials of degree \(b\) over \(\mathbb F_q\) with nonzero constant term. Products below are formal power series, so only finitely many factors affect a given coefficient. Unique factorization gives
\[
 \sum_{b\ge0}N_b z^b
 =\prod_{h\ne t}(1+z^{\deg h})
 =\frac{1-qz^2}{(1-qz)(1+z)},
 \tag{50}
\]
where \(h\) runs through monic irreducibles. For \(b\ge1\), extraction gives
\[
 N_b=\frac{q-1}{q+1}\big(q^b-(-1)^b\big).
\]
Indeed multiplication by \(1+z\) gives the recurrence with right hand side \(q^b-q^{b-1}\) for \(b\ge2\) and \(N_1=q-1\).

For odd \(q\) write \(\chi\) for the quadratic character on the nonzero elements and let \(D_b\) be the sum of \(\chi(f(0))\) over these \(N_b\) polynomials. Over all monic polynomials of positive degree with nonzero constant term the signed sum is zero, since each nonzero constant term occurs equally often. The corresponding series including degree zero is 1. Using \(1+x=(1-x^2)/(1-x)\) on each irreducible yields
\[
 \begin{aligned}
 \sum_{b\ge0}D_bz^b
 &=\prod_{h\ne t}(1+\chi(h(0))z^{\deg h})\\
 &=\prod_{h\ne t}(1-z^{2\deg h})
 =\frac{1-qz^2}{1-z^2}.
 \end{aligned} \tag{51}
\]
Consequently \(D_b=0\) for odd \(b\) and \(D_b=1-q\) for positive even \(b\). Exactly
\[
 \tfrac12\big(N_b+\chi((-1)^b)D_b\big)
\]
have \((-1)^bf(0)\) a square. In particular both this count and the unrestricted count are bounded below by an absolute positive multiple of \(q^b\) for \(b\ge3\). The signed error does not grow with \(b\).

\subsection{From polynomials to operators}

We count the choices for \(S\) on the \emph{given} standard \(b\)-space. The constants in \(\asymp\) are independent of the field, dimension and type. We use (29), with a zero-dimensional group of order one.

In odd characteristic, for a fixed \(f\) with \(k\) distinct irreducible factors there are \(2^k\) choices of square classes for the coefficient in the trace form. A change of generator multiplies the coefficient by a square and realizes every such change. Changing just one class multiplies the determinant by a nonsquare, since the determinant of multiplication is the norm and the norm of a generator of a finite field's multiplicative group generates the base multiplicative group. Hence exactly \(2^{k-1}\) choices give the ambient form. Each choice gives a single isometry orbit of operators. The stabilizer has order \(2^k\) by (49) with \(u=1\). Thus \(f\) contributes \(|O_I(b,q)|/2\) different self-adjoint operators. The associated form with matrix \(S\) has determinant \((-1)^bf(0)\).

For even \(q\), every unit coefficient gives the same class. The form \(x,y\mapsto\operatorname{Tr}(cxy)\) for a unit \(c\) is nonalternating because squaring is surjective and the linear functional \(\operatorname{Tr}(c\,\cdot)\) is nonzero. The same is true for the form with coefficient \(ct\), since \(t\) is a unit modulo \(f\). Both are therefore standard up to congruence. The stabilizer is trivial by uniqueness of square roots. This contributes \(|O_I(b,q)|\) operators per polynomial.

For the Hermitian count, (49) again gives a single orbit for each \(f\), with centralizer size
\[
 Z_f=\prod_{h\mid f}(q^{\deg h}-(-1)^{\deg h})
\]
over monic irreducible divisors. The factors count a norm kernel or a split norm kernel, respectively. Controlling each by \(2q^{\deg h}\) would be expensive for a polynomial with many factors. Instead let
\[
 Y(f)=\sum_{h\mid f}q^{-\deg h}.
\]
For a uniform monic polynomial of degree \(b\), with no conditioning, the probability of divisibility by a specified degree \(d\le b\) irreducible is \(q^{-d}\). Since there are at most \(q^d/d\) such irreducibles,
\[
 \mathbb E Y\le\sum_{d\ge1}q^{-d}/d\le\log 2.
\]
By (50) at least a quarter of all polynomials are eligible for \(b\ge3\). Markov's inequality discards fewer than an eighth of all polynomials at threshold 8. The remaining eligible ones have \(Z_f\le q^b\exp(8)\) by \(\log(1+x)\le x\). Hence their orbits give at least a constant times \(q^{b^2}\) operators.

Combining the orthogonal counts with (50)--(51) gives at least a constant times \(q^{b(b+1)/2}\) operators, even if we impose the determinant constraint in the odd case. These are counts of matrices in ambient coordinates. The orbit calculation has already divided by the stabilizers of the trace descriptions.

\subsection{Counting the rectangular realizations}

For each \(S\) just counted, the matrices \(X\) realizing it are the isometric embeddings of the nonsingular form with matrix \(S\) into the standard \(c\)-space. Choose one permissible type for the perpendicular complement. In odd characteristic a positive-dimensional complement of the required determinant type always exists. In dimension zero the determinant constraint was imposed. In even characteristic use the standard complement, allowing the zero space. In the Hermitian case there is a unique type.

Existence follows by orthogonal direct sum and classification. Embeddings with the specified complement type form one orbit of the ambient group because one can extend an isometry on the images by any isometry of the complements. The stabilizer fixes the image pointwise and acts freely as the full isometry group of the complement. Thus the number in this orbit is comparable to
\[
 \begin{cases}
 q^{bc-b(b+1)/2}&\text{bilinear},\\
 q^{2bc-b^2}&\text{Hermitian}.
 \end{cases} \tag{52}
\]
In the bilinear case the exponent is the difference of \(c(c-1)/2\) and \((c-b)(c-b-1)/2\). In the Hermitian case it is the difference of the two squared dimensions. Multiplying by the operator counts and dividing by \(|K|^{bc}\) proves Theorem~\ref{mat}.

The proof yields more than a uniform constant in the large-field limit. For square matrices the determinant restriction affects roughly half the eligible odd-field operators, while the number of realizing embeddings includes the full orthogonal group. These effects have to be counted together. The following independent estimate gives an explicit large-field bound in every aspect ratio.

\begin{corollary}\label{qbound}
Uniformly in \(1\le b\le c\), test (48) rejects with probability \(O(1/q)\).
\end{corollary}
\begin{proof}
Use (29) again, now retaining the leading constants. Each product of the factors \(1\pm q^{-i}\) with distinct \(i\ge1\) lies between \(1-O(1/q)\) and \(1+O(1/q)\), by summing the geometric series and bounding the product above by an exponential. A repeated factor for an even orthogonal dimension has the same effect. All estimates are for \(q\) sufficiently large with absolute constants.

For an odd field every positive-dimensional orthogonal order has leading constant 2. Thus \(|O_I(b,q)|/2\) has leading constant 1. When \(c>b\) use all \(N_b\) polynomials, and the leading constants of the two groups in the embedding quotient cancel. When \(c=b\), the quotient has leading constant 2. Equation (51) gives a polynomial fraction \(\frac12+O(1/q)\), since the discrepancy is zero in degree one and at most \(q-1\) in every larger degree. The product again has leading constant 1. For an even field all the bilinear orders in the chosen orbits have leading constant 1 and \(N_b/q^b=1-O(1/q)\).

For Hermitian spaces retain all eligible polynomials and use the lower bound
\[
 q^b/Z_f\ge \exp(-Y(f))\ge1-Y(f).
\]
The unconditional mean of \(Y\) is at most \(1/(q-1)\). Thus the normalized sum of orbit sizes has lower bound \(1-O(1/q)\) by (50), and the order factors in the embedding count also have leading constant 1. This proves the claim including bounded \(b\).
\end{proof}

In particular the matrix branch has a second asymptotic regime even though a fixed-field squarefree test need not become almost sure as \(b\) grows. For instance over a fixed field the probability of a singular square \(X\) is already bounded below by \(1/|K|\), by the usual basis count. Such inputs necessarily fail (48).

\section{Uniform bounds and transporter counts}

\subsection{Bit complexity and assembly}

Write \(\lambda=1+\lceil\log_2|K|\rceil\) and \(m=abc\). Coefficient multiplication and polynomial reduction in a polynomial-basis field have bit cost polynomial in \(\lambda\). Inversion of a nonzero element may use exponent \(|K|-2\). Unitary conjugation uses exponent \(q\). Both require \(O(\lambda)\) field multiplications. Thus we need only a polynomial bound for the linear algebra and the exponents used in the preceding sections.

The \(c\) powers of \(S\) can be formed with \(O(c^4)\) field operations. Forming (3)--(5) then uses a fixed number of nested loops with every range at most \(m\). To generate a matrix algebra of size \(n\) from \(l\) matrices, the queue in Section 2 makes at most \(ln^2\) multiplications and span tests. Even elimination from scratch for each span test uses \(O(n^6)\) operations. Each of the two intertwiner computations uses at most \(ln^2\) equations in \(n^2\) variables. Here \(l\) is either \(c\) or \(b^2\). All other tests on this branch use linear algebra on arrays of polynomial size or scalar powers of bit length \(O(\lambda)\). Neither spectral projection nor subspace enumeration is part of the algorithm.

For any sufficiently large fixed \(h\), take all sources when \(b\le h\), use (48) for \(a=1,b>h\), and use (6) otherwise. Sections 2 and 3 and Theorems~\ref{small} and \ref{mat} prove exact decision and (2). For \(a\ge2\), (16) and (47) give (1), since acceptance on the bounded branch can only decrease failure. Increase \(h\) until the large-median failure bound is at most \(1/2\) for all \(b>h\), and also \(h\ge b_1,b_0\). Then \(\delta=\min(1/2,\eta)\) works. This proves Theorem~\ref{main}.

Choosing a fixed cutoff here is an existence argument with large absolute constants. It leaves a practical alternative. Test (6) or (48) first, irrespective of \(h\). These tests by themselves certify correctness whenever they succeed, even for a small format where the density estimate is vacuous. One needs the bounded algorithm only to guarantee acceptance on the rest of the small formats.

\subsection{Avoiding the loss in the change of measure}

We give a sharper conclusion. The proof is separate from the preceding transfer so the elementary second-moment route to Theorem~\ref{main} remains available. Retaining information about the radical of a random form removes the square root from the exceptional probability.

\begin{theorem}\label{strong}
For the same predicate and algorithm, if \(a\ge2\), then
\[
 \Pr[\text{source rejected}]
 \le C'\frac{(1+\log b)^2}{b} \tag{53}
\]
for an absolute constant \(C'\).
\end{theorem}

The point of the refinement is the case \(c\) close to \(ab\). Put \(n=\min(c,ab)\) and \(m'=\max(c,ab)\). Far from a square matrix one could use (38) directly. Indeed the positive-rank terms in its three series have total \(O(q^{-(m'-n)})\) for \(m'>n\). The Gram law is then within \(O(q^{-(m'-n)/2})\) of uniform in total variation. This suffices if \(m'-n\ge 2\log_q b\), and says little when \(m'=n\).

Here is the alternative. The law of \(XX^*\) for a uniform \(n\)-by-\(m'\) matrix is invariant under \(C\mapsto LCL^*\) for every \(L\in\mathrm{GL}_n(K)\). Conditional on each congruence orbit it is uniform. The unconditional uniform form has the very same conditional distribution. We prove the sieve estimate on all but a small collection of orbits, and use the second moment only to discard that collection. The primary spaces still refer to an operator, so the argument must keep track of two forms at once.

\subsection{Mass of a prescribed radical and type}

Let \(J\) be a fixed nonsingular ambient Gram matrix in dimension \(v\). Under the uniform self-adjoint law for \(L\) relative to \(J\), the matrix \(C=JL\) is a uniform form of the corresponding symmetry, since this identification is a linear bijection over the fixed field. Write \(u\) for the dimension of the radical of \(C\), \(l=v-u\), and \(\tau\) for the congruence type of the induced nonsingular form on its quotient. Write \(p_v(u,\tau)\) for the probability of this orbit in the uniform form law. It is independent of \(J\).

Call a type ordinary if it is one of the two odd symmetric types, the unique Hermitian type, or the nonalternating symmetric type in characteristic two. Put
\[
 \alpha(u)=
 \begin{cases}
 u(u+1)/2 &\text{symmetric},\\
 u^2 &\text{Hermitian}.
 \end{cases}
\]
All types here are types for the quotient of \(C\). Write \(Q=|K|\), \(g_v=\prod_{i=1}^v(1-Q^{-i})\), and let \(o_l(\tau)\) be the order of the isometry group divided by \(q^{l(l-1)/2}\) in the symmetric case and by \(q^{l^2}\) in the Hermitian case. The exact formula is
\[
 p_v(u,\tau)=q^{-\alpha(u)}
          \frac{g_v}{g_u\,o_l(\tau)} . \tag{54}
\]
For the zero quotient take the unique type and \(o_0=1\). Choose the radical in \(Q^{ul}g_v/(g_u g_l)\) ways. On the quotient the number of forms of type \(\tau\) is \(|\mathrm{GL}_l(K)|\) divided by its isometry group order. Pullback determines the form uniquely. Division by the total number of forms gives (54).

For ordinary types \(p_v(u,\tau)\asymp q^{-\alpha(u)}\). The alternating type of positive even rank \(l\) in characteristic two has mass \(O(q^{-\alpha(u)-l})\) because its normalized group order has an additional factor \(q^l\). For ordinary types at dimensions \(v\) and \(v-s\) with \(v-s-u>0\),
\[
 \frac{p_{v-s}(u,\tau')}{p_v(u,\tau)}
 =1+O\big(q^{-(v-s-u-1)/2}\big). \tag{55}
\]
Indeed \(g_u\) cancels and the tails of the products in (29) and (54) have this bound. For odd symmetric forms the factor two cancels regardless of either determinant type. This uniformity matters because a prescribed summand affects the required type on the complement.

\subsection{Discarding exceptional form orbits}

In dimension \(n\), retain ordinary orbits with
\[
 u\le n/8,\qquad q^{\alpha(u)}\le b^{16}. \tag{56}
\]
This retains \(u=0\) for arbitrarily large fields. By (54) the total uniform mass from larger \(u\) than \(n/8\) is \(O(2^{-n^2/128})\). The mass from the second inequality failing is \(O(b^{-16})\) by a geometric tail. At smaller \(u\) the exceptional alternating types have total mass \(O((n+1)2^{-7n/8})\). By (39) and Cauchy--Schwarz, the discarded mass under the Gram law is \(O(b^{-8})\) for \(n\ge b\) sufficiently large.

\subsection{Joint primary moments within a retained orbit}

Fix a retained orbit \((u,\tau)\). Use the standard \(J=I\) at dimension \(n\), so that conditioning on the type of \(C\) is precisely the congruence conditioning for the smaller Gram matrix. Take distinct polynomials \(h_1,\dots,h_j\) from Section 7 with \(1\le j\le k\), total degree \(s\le kL\le n/128\). For a decomposition realizing their simple occurrence the operator and both forms \(J,C\) are block diagonal in adapted coordinates. On each prescribed block the operator is invertible and \(C\) is nonsingular. In the even symmetric case this block of \(C\) is nonalternating, by the trace description with coefficient multiplied by the nonzero root as in Section 11. The whole radical must be on the complement.

Return to the orbit count preceding (35), now restricting the complementary operator. For each assignment of ambient block types, the corresponding block of \(C\) is determined up to congruence. In the odd case its determinant is the determinant of the block of \(J\) multiplied by \((-1)^{\deg h_i}h_i(0)\). Hence there is precisely one required complementary quotient type \(\tau'\) in odd characteristic, with quotient dimension \(n-s-u>0\). In the Hermitian case there is one type as well. In the even symmetric case any complementary quotient type gives a nonalternating total quotient, since a prescribed summand already has a vector of nonzero self-pairing.

For a complementary ambient form of ordinary type the old avoidance probability must be replaced, after conditioning, by
\[
 \frac{\Pr[\text{required orbit on complement and avoidance}]}
      {p_n(u,\tau)} .
\]
Here the probability upstairs is in the uniform complementary operator law. Ignore avoidance first. Equation (55) gives \(1+O(q^{-(n-s-u-1)/2})\) for this ratio. In even characteristic one adds the alternating quotient probability when available, which after division is \(O(q^{-(n-s-u)})\) by (54). Restoring avoidance costs at most
\[
 C j q^{-D}/p_n(u,\tau)\le C' k b^{16} q^{-D}
\]
by (31) and (56). Use of an unconditional union bound in the numerator avoids any independence assumption on the remaining spectrum and the form type.

There is one more term in the even symmetric count. The complementary \emph{ambient} form \(J\) itself can be alternating. As after (34), before conditioning its total contribution relative to the product of weights is \(O(q^{-(n-s)})\). Restricting the event and dividing by \(p_n(u,\tau)\) increases this bound by at most \(O(b^{16})\). The two appearances of alternating forms are thus controlled separately.

Combining the ratios with the ambient group-order ratios as in (35) proves the same joint estimate under the retained conditional law, with error at most
\[
 C b^{16}\big(kq^{-D}+q^{-n/3}\big)
\]
for all sufficiently large \(b\). Indeed \(s\le n/128\), \(u\le n/8\), so \((n-s-u-1)/2\ge n/3\). The factors \(2^{-j}\) in the odd case again make the sum over type choices an average. Nothing exponential in \(j\) is lost in this estimate.

Apply (36) and (37). The new error times \(e^\mu\) is still \(O(b^{-5})\) by (28). Hence the probability of no simple block is \(O((1+\log b)^2/b)\) on every retained orbit, with the same constant. Averaging under the Gram law and adding \(O(b^{-8})\) proves this bound for the smaller Gram matrix. By (40) it also supplies the spectral event on the middle space. The fixed-subspace calculation (42)--(46) is unchanged, since it takes place in the original tensor probability space. Replacing (41) by this new bound, and including (16), proves Theorem~\ref{strong}.

\subsection{Counting transporters on the algebra class}

For two tensors define the transporter to be the set of triples of isometries carrying the first to the second. It is empty or a coset of the stabilizer. We give a direct extension count on the class (6). This provides a second way to compute the quantity studied for this class in \cite[Section 10.4]{Ganz}, and makes the treatment of a degenerate image explicit.

Let \(z\) be the order of the norm-one scalars, so \(z=2\) in odd orthogonal spaces, \(z=1\) in even orthogonal spaces and \(z=q+1\) for unitary spaces. Let \(U\) be the column space of \(F\), enlarged by \(e\) in even orthogonal spaces. For a subspace \(U\) of the middle space denote the order of its pointwise stabilizer by \(s(U)\).

\begin{theorem}\label{transport}
On (6) the transporter cardinality is zero for a negative decision and otherwise equals
\[
 z^2s(U). \tag{57}
\]
It is computable in deterministic polynomial bit time, even when \(F\) has dependent columns and the form on \(U\) has a nonzero radical.
\end{theorem}

\begin{proof}
Consider a stabilizing triple. By (7) its last isometry commutes with the whole \(b\)-algebra, hence is \(\rho I\). This scalar drops out of (5), so the first isometry commutes with the whole \(a\)-algebra and equals \(\pi I\). Both scalars have norm one. The middle isometry must act by \((\pi\rho)^{-1}\) on the column space. Multiplying it by \(\pi\rho\) identifies these choices with the pointwise stabilizer. In even characteristic for the bilinear form the scalars are trivial and every isometry fixes \(e\). Conversely every such choice fixes the tensor. This proves (57). We detail the counting algorithm next.
\end{proof}

\subsection{A product over an arbitrary flag}

Choose any completion of a basis of \(U\) to an ambient basis. At a step write \(L\) for the current span, \(x\) for the next vector, and \(R=L\cap L^\perp\), of dimension \(r\). Put \(d=c-\dim L\). The pointwise stabilizer of \(L\) has orbit on \(x\) equal to
\[
 \{y\in x+L^\perp:B(y,y)=B(x,x)\}\setminus L. \tag{58}
\]
One inclusion follows by pairing with every vector in \(L\). Conversely such a \(y\) defines an injective partial isometry fixing \(L\) and carrying \(x\) to \(y\), and Section 3 extends it. Its stabilizer inside the pointwise stabilizer of \(L\) is the pointwise stabilizer of \(L+Kx\). Multiplying these orbit sizes down to the full space gives \(s(U)\).

In all cases the intersection of \(x+L^\perp\) with \(L\) is empty or a coset of \(R\). In the latter case find one point by elimination. Its norm is the common norm of the whole coset, since \(R\) is in the radical of \(L\). Subtract \(|K|^r\) if this norm agrees with the prescribed norm, and zero otherwise. It remains to count before subtraction.

In the even bilinear case the coset already has constant norm, by pairing with \(e\in L\). Use \(q^d\). In the other cases choose a complement \(D\) of \(R\) in \(L^\perp\). Its restriction is nonsingular since \(R\) is also the radical of \(L^\perp\). Write \(y=x+z+w\) for \(z\in D,w\in R\). The norm equation is
\[
 B(z,z)+B(x,z)+B(z,x)+B(x,w)+B(w,x)=0.
\]
If \(B(x,R)\ne0\), the last two terms together are a nonzero linear functional on \(R\) over \(\mathbb F_q\). For Hermitian spaces this uses surjectivity of the field trace, valid also in characteristic two. The count before subtraction is then \(|K|^d/q\).

Otherwise write \(x=x_D+x'\) with \(x'\perp D\). We need \(|K|^r\) times the number of vectors of norm \(B(x_D,x_D)\) in \(D\), by translating \(z\) by \(x_D\). The zero-dimensional space contributes one only for norm zero. We give the other counts for reference.

\subsection{Computing the norm counts}

In a Hermitian space of dimension \(j>0\), denote the counts at zero and at one specified nonzero value by \(A_j,B_j\). The latter is independent of the nonzero value by norm surjectivity. Orthogonal splitting of a unit line gives
\[
 A_{j+1}=A_j+(q-1)(q+1)B_j,\qquad
 A_j+(q-1)B_j=q^{2j}.
\]
Start with \(A_0=1,B_0=0\). These recurrences suffice, including when the ambient field has characteristic two.

In odd characteristic write \(\Delta\) for the determinant of a Gram matrix on \(D\), and set \(\chi(0)=0\). For \(j=2l>0\) the number at \(t\) is
\[
 q^{j-1}+\chi((-1)^l\Delta)q^{l-1}
 \begin{cases}q-1&t=0,\\-1&t\ne0.\end{cases}
\]
For \(j=2l+1\) it is \(q^{j-1}+\chi((-1)^l\Delta t)q^l\).
Indeed, for a nontrivial additive character \(\psi\), set \(G=\sum_x\chi(x)\psi(x)\). A one-dimensional sum at nonzero coefficient \(u\) equals \(\sum_x\psi(ux^2)=\chi(u)G\) by counting preimages of squaring. Also \(\bar G=\chi(-1)G\) and
\[
 |G|^2=\sum_{z\ne0}\chi(z)\sum_{v\ne0}\psi((z-1)v)=q,
\]
by substitution \(x=zv\) in the double sum. Thus \(G^2=\chi(-1)q\). Diagonalize the form and average \(\psi(s(B(y,y)-t))\) over all \(s\). The \(s=0\) term gives \(q^{j-1}\), and the remaining sum is
\[
 q^{-1}\chi(\Delta)G^j
 \sum_{s\ne0}\chi(s)^j\psi(-st).
\]
In even dimension the last sum is \(q-1\) or \(-1\). In odd dimension it is \(\chi(-t)G\). Substitution gives the asserted formulas.

All these counts use elimination, quadratic character tests and integer operations with polynomially many bits. The product is bounded by the order of the ambient general linear group. There are at most \(c\) steps. This finishes the algorithmic assertion of Theorem~\ref{transport}. In combination with Theorem~\ref{strong}, exact counting is therefore available with failure probability \(O((1+\log b)^2/b)\) for \(a\ge2\), allowing failure whenever (6) fails.

For example, in an even bilinear space of dimension \(2m\), take \(U=Ke\). Complete first by a vector \(x\) pairing to one with \(e\). Then (58) has \(q^{2m-1}\) elements and the new plane is nonsingular. Its perpendicular is alternating. The remaining factor is \(|\operatorname{Sp}_{2m-2}(q)|\), recovering the even-dimensional formula in (29). If the dimension is odd, \(Ke\) itself is nonsingular and the entire complement is alternating. These checks also show why replacing an arbitrary column space by a nondegenerate one of the same dimension can change the answer.

\section{More than three factors}

A product of isometries of individual factors acts isometrically on their tensor product. The converse fails. A triple of grouped isometries witnessing equivalence can thus give a false positive for the original question. We show that the two intertwiner lines already recovered, together with a sufficiently large subspace of the remaining group, suffice to restore all the individual constraints.

\subsection{Statement and grouping rule}

Let \(d\ge3\) and consider labeled modes of dimensions \(n_1,\ldots,n_d\ge2\), all with the same convention on the field and form as in Section 1. The action is the product of the \(d\) isometry groups. There are no permutations of equal-dimensional modes in the equivalence relation. Let \(M=\prod_i n_i\).

Sort the modes in nonincreasing order, with a deterministic tie rule. Put the first three in three separate groups. At each later step assign the next mode to a group whose current product of dimensions is smallest, breaking ties deterministically. Order the three final products as \(a\le b\le c\) and arrange the grouped tensor in the order \(a,c,b\). This defines \(b\) from the original format alone.

\begin{theorem}\label{more}
There is a deterministic polynomial bit-time partial decision procedure for the labeled product action, with an invariant source predicate and exact answers against arbitrary targets on accepted sources. Its rejection probability on a uniform source is at most
\[
 C''(1+\log b)^2/b
\]
with an absolute constant independent of \(d\). It can accept every source with \(b\) below any fixed threshold. In particular it can have an absolute positive density for all formats. The running time is polynomial in \(M(1+\log q)\), with exponent independent of \(d\).
\end{theorem}

A one-dimensional mode can first be removed by absorbing its scalar into another mode. With fewer than three nontrivial modes one may pad by unit modes and apply the matrix or bounded case. The displayed high-density bound is asserted for at least three nontrivial modes.

\subsection{A numerical property of the grouping}

Suppose the \(c\)-group is a singleton. In this case we leave the last step to the extension theorem. Suppose instead that it contains at least two factors. Write \(t\) for the last dimension assigned to this group and \(p\) for its product immediately before that assignment. At that time the other two products were at least \(p\), so their final values are at least \(p\). Also the largest constituent \(n_{\max}\) of the \(c\)-group was present before that assignment and \(t\le n_{\max}\le p\). Consequently
\[
 c=pt\le a^2\le ab,\qquad
 e:=\min_{i\text{ in }c\text{-group}}c/n_i=c/n_{\max}\ge t.
 \tag{59}
\]
If \(t<b/2\), then \(c<ab/2\). Otherwise \(e\ge b/2\). Thus a near-square flattening with a composite middle group necessarily has a large complementary dimension for each local factor.

For four equal dimensions \(n\) one has \(a=b=n,c=n^2\). Requiring an invertible middle flattening would cost a fixed positive fraction over a fixed field. Instead we allow a kernel of dimension strictly below \(n/2\).

\subsection{Recovering local transformations on a subspace}

The following linear-algebra fact works over any field. Write \(V=\bigotimes_{i\in I} V_i\) of dimension \(c\). For \(T\in\operatorname{End}(V_i)\) denote by \(\iota_i(T)\) its action on that factor with identities elsewhere. A nonzero \(\iota_i(T)\) has rank at least \(c/\dim V_i\), by the rank formula for tensor products.

\begin{lemma}\label{recover}
Let \(U\subset V\) have codimension \(r\), with
\[
 2r<\min_{i\in I}c/\dim V_i.
\]
Given an injective linear map \(f:U\to V\), one can decide by linear algebra whether it extends to an invertible product map on \(V\). If it extends, the lines of all factors are unique, and the product map itself is unique.
\end{lemma}

\begin{proof}
Fix \(i\) and a matrix unit \(T\) on \(V_i\). Put
\[
 U_T=\{x\in U:\iota_i(T)x\in U\}.
\]
This space has codimension at most \(2r\) in \(V\), since membership imposes two sets of at most \(r\) linear conditions. Compute a basis and solve for \(Y_T\in\operatorname{End}(V_i)\) in the linear system
\[
 \iota_i(Y_T) f(x)=f(\iota_i(T)x)\qquad(x\in U_T). \tag{60}
\]
Any two solutions have difference acting as zero on \(f(U_T)\), a subspace of codimension at most \(2r\). The rank bound forces this difference to vanish. If \(f\) is the restriction of a product with factors \(D_i\), the solution exists and is \(D_iTD_i^{-1}\). A scalar multiplying the whole product has no effect on (60).

Reject any inconsistent system. For each \(i\) solve \(D_iT=Y_TD_i\) simultaneously over its matrix units. If an invertible solution exists all solutions are its scalar multiples, by commuting with the full matrix algebra. Thus it suffices to require a line with invertible generator. Form the product of chosen generators and compare its restriction to \(U\) with \(f\) up to a common nonzero scalar. Reject a failed comparison. Otherwise absorb that scalar into the first factor. The result is a genuine extension. Since \(U\ne0\), the scalar is determined. All factors were determined up to scalars, proving uniqueness.
\end{proof}

The proof works with singular matrix units. One never inverts a matrix unit in defining \(U_T\). For example, taking inverse images of \(U\) under a rank-one operator on a local space imposes at most \(r\) equations even if an entire coordinate summand already maps to zero. This is useful in small characteristic, where generating the local algebra by specially chosen isometries could be more difficult.

\subsection{Scalar factors and exact decision}

For each invertible local representative \(D_i\) check \(D_i^*D_i=m_i I\) for a nonzero multiplier \(m_i\) in the fixed field. Check that \(m_i^{-1}\) is a norm of a scalar by Section 3. Each line then contains an isometry. If the required product of the normalizing scalars is \(\gamma\in K^\times\), there is only one more condition,
\[
 \bar\gamma\gamma=\prod_i m_i^{-1}. \tag{61}
\]
Indeed choose any normalizations existentially. The ratio between the required product and the chosen product has norm one, so multiply one chosen normalization by this ratio. This proves sufficiency without producing the choices. Necessity follows by taking norms.

Use (6) on the grouped source. If the middle group is composite, require in addition that
\[
 r=c-\operatorname{rank}F<e/2. \tag{62}
\]
Grouping preserves the standard forms because the Gram matrices tensor to the identity. The grouped isometries induced by local isometries therefore preserve both tests.

First perform the grouped decision. A negative answer is decisive. On a positive answer retain \(P_0,X\) of Section 3. They span the lines of the first and last grouped isometries in every solution. To test whether a representative is a product, regard its matrix entries as a tensor with one index pair per constituent. Flatten the first pair against the rest. Rank one gives a product of two nonzero arrays by selecting a nonzero entry and its row and column. Iterate on the remaining array. Reject any failure. Each factor is invertible since their product tensor is invertible. This determines the local lines uniquely by uniqueness of the two lines in a rank-one decomposition.

Test each constituent line of \(P_0,X\) for a local isometry. For a singleton middle group this completes the decision. In fact each grouped isometry on either line is itself a product of local isometries. Normalize each constituent locally. Their product is an isometry on the line, so its ratio to the required grouped isometry has norm one and can be absorbed into any constituent. This leaves the grouped middle isometry unchanged.

For a composite middle group take \(H,D\) from Section 3.3. Since \(P_0,X\) act invertibly on the other groups, \(U=\operatorname{im}H=\operatorname{im}F\). The rule \(f(Hv)=Dv\) is well defined and injective by the kernel check. In characteristic two this follows by restriction of the augmented kernel check and removal of a nonzero scalar. A true local solution makes \(f\) the restriction of a product map, possibly multiplied by a nonzero scalar. Include that scalar in one factor for Lemma~\ref{recover}. Apply the lemma using (62) and reject a failed extension.

Take the resulting exact middle extension together with the factorizations of \(P_0,X\). The combined product now carries the source exactly to the target. Test the remaining local lines and apply (61) with \(\gamma=1\) to the entire list. Passing gives a true local solution. Conversely any solution has the recovered lines by Section 3, rank-one factorization and Lemma~\ref{recover}. Since the tensor is nonzero by (6) and \(b\ge2\), its scalar product must be one. Thus all the tests are necessary.

\subsection{Probability, small products and running time}

The regrouping permutes entries, so the grouped source is still uniform. The bound of Theorem~\ref{strong} applies to failure of (6) by its proof, enlarging the constant on bounded sizes. For composite \(c\), put \(u=\lceil e/2\rceil\). If (62) fails, the left kernel of \(F\) contains a \(u\)-space. A fixed such space annihilates all \(ab\) independent columns with probability \(|K|^{-uab}\). By (15) the additional failure is bounded by
\[
 4|K|^{-u(ab-c+u)}. \tag{63}
\]
In the first case of (59) one has \(ab-c>ab/2\). In the second \(u\ge b/4\) and \(ab\ge c\). Hence this additional failure is exponentially small in \(b\), uniformly in the field and number of factors. No independence between the two tests is needed.

For bounded \(b\), if \(c\) is composite, (59) bounds all three products. Since the modes have dimension at least two, the number of modes is bounded too. Apply Lemma~\ref{finite} to the original local action equations. If \(c\) is a singleton, the number and sizes of all other modes are bounded. Use Section 10 with \(L\) the transpose of the tensor product of their individual matrices. The degrees remain bounded. This supplies the all-input branch.

In general \(d\le\log_2 M\). There are at most \(dM^2\) local matrix units and each system in (60) involves arrays with dimensions polynomial in \(M\). All product tests and flattenings can be carried out on the explicit arrays. The field costs are as before, and the polynomial exponent is independent of \(d\). This proves Theorem~\ref{more}.

\begin{corollary}
On the domain (6), (62) with composite middle group, every nonempty transporter for the labeled local action has cardinality \(z^{d-1}\).
\end{corollary}
\begin{proof}
The local lines are forced. Relative to one solution, every other solution consists of scalar changes of norm one, with product one because the source is nonzero. Choosing any \(d-1\) determines the last.
\end{proof}

For a singleton middle group the corresponding formula is \(z^{d-1}s(U)\), using the marked \(U\) in even characteristic. Indeed each of the other \(d-1\) local stabilizing factors is a scalar, and their product prescribes the middle action on the column space. This gives the pointwise stabilizer factor just as in (57).

\subsection{Limitations of the reduction}

The subspace hypothesis in Lemma~\ref{recover} cannot simply be deleted. For example, let \(V=V_1\otimes V_2\) and let \(U\) be a coordinate hyperplane of \(V_1\) tensored with \(V_2\). Any invertible transformation of \(V_1\) fixing that hyperplane pointwise acts trivially on \(U\) after tensoring by the identity. A shear gives a nonscalar example. Thus even the restriction of the identity can have many product extensions in the general linear problem. This example has codimension \(\dim V_2\) and leaves open the best possible constant in the lemma.

The results also depend on having labeled modes, on the given standard forms, and on the one-source distribution. A successful grouped comparison alone does not resolve equivalence under permutation of factors or under independent general linear transformations. In particular the four-mode example concerns orthogonal and unitary actions.

\clearpage\appendix\section{Low-rank perturbations and generation}
\subsection{Two obstructions to generation}
In the bilinear case, let \(K=\mathbb F_q\), let \(V\) have dimension \(n\), and let \(B\) be a nondegenerate \(\epsilon\)-symmetric bilinear form, where \(\epsilon^2=1\). Thus
\[
 B(x,y)=\epsilon B(y,x).
\]
Let \(S\) be any fixed \(B\)-self-adjoint operator. Independently sample uniform pairs \((x_j,y_j)\in V^2\), \(1\le j\le m\), and put
\[
 r=2m,\qquad
 H=S+H_0,\qquad
 H_0(v)=\sum_{j=1}^m\bigl(B(y_j,v)x_j+\epsilon B(x_j,v)y_j\bigr).
\]
Independently sample \(T\) uniformly either from all \(B\)-self-adjoint operators or from those for which \(B(-,T-)\) is alternating. For the second option, assume characteristic two or alternating \(B\).

In the Hermitian case, let \(K=\mathbb F_{q^2}\), and let \(B\) be nondegenerate Hermitian, conjugate-linear in its first argument and linear in its second. Use
\[
 H_0(v)=\sum_{j=1}^m\bigl(B(y_j,v)x_j+B(x_j,v)y_j\bigr),
\]
with fixed self-adjoint \(S\), and independent uniform self-adjoint \(T\).

In every case, if
\[
                         256\le r\le n/2,
\]
then
\[
 \boxed{\Pr\bigl[K[H,T]\ne\operatorname{End}_K(V)\bigr]
       \le 640q^{-r/128}.}                                      \tag{A.1}
\]
One can of course replace the right side by its minimum with \(1\). For the smallest permitted \(r\), the displayed bound can be vacuous. This does not affect its universal validity or asymptotic decay.

Here \(K[H,T]\) denotes the unital \(K\)-algebra generated by the two operators. All probabilities are on precisely the finite uniform sample spaces in the target. In the Hermitian case, \(q\) is the size of the fixed field, not the size of \(K\).

We prove the estimate in three steps.

\par\noindent (1) Bound the probability of a common proper nonzero invariant subspace by \(384q^{-r/128}\).
\par\noindent (2) If the generated algebra is irreducible but proper, show that its entire commutant is an adjoint-stable extension field of degree at least two.
\par\noindent (3) Bound the probability of commuting with any such field by \(256q^{-r/128}\).

Adding these proves (A.1).

The proof below develops all the counting estimates. Its algebraic background consists of finite-dimensional density, the fact that a finite division ring is a field, and elementary finite-field and linear-algebra facts.

\subsection{Counting conventions}
Write \(Q=|K|\). Thus \(Q=q\) in the bilinear case and \(Q=q^2\) in the Hermitian case. A star on a matrix means transpose in the bilinear case and conjugate transpose in the Hermitian case.

For all \(a\ge0\),
\[
 \frac14 Q^{a^2}\le |\mathrm{GL}_a(Q)|\le Q^{a^2}.                 \tag{A.2}
\]
Indeed the normalized factor is \(\prod_{j=1}^a(1-Q^{-j})\). For \(Q=2\), its first two factors have product \(3/8\), while the remaining factors have product at least
\(1-\sum_{j\ge3}2^{-j}=3/4\).
This gives \(9/32>1/4\). \(a=0,1\) and larger \(Q\) are immediate.

Consequently the Gaussian coefficient satisfies
\[
 Q^{s(N-s)}\le \genfrac{[}{]}{0pt}{}{N}{s}_Q\le4Q^{s(N-s)}.                      \tag{A.3}
\]
For the lower bound, in the normalized product each numerator factor
\(1-Q^{-(N-i)}\) is at least its corresponding denominator factor
\(1-Q^{-(s-i)}\).

For a uniform \(a\)-by-\(b\) matrix \(M\),
\[
 \Pr(\operatorname{rank}M=s)\le4Q^{-(a-s)(b-s)}.                 \tag{A.4}
\]
Choose its \(s\)-dimensional image in \(K^a\), and then at most \(Q^{sb}\) maps into that image. Divide by \(Q^{ab}\) and use (A.3).

\subsection{Removing every fixed shift from linear events}
Write \(P(x,y)\) for the summand of \(H_0\) belonging to a single pair. Fix all the first vectors \(x_1,\ldots,x_m\). The map
\[
 f_x:V^m\longrightarrow G=\operatorname{End}_K(V),\qquad
 (y_j)\longmapsto\sum_j P(x_j,y_j)
\]
is an additive homomorphism, including in the Hermitian case. For any additive subgroup \(L\) and any \(z\in G\), the inverse image \(f_x^{-1}(z+L)\) is empty or a coset of \(f_x^{-1}(L)\). Hence its cardinality is at most \(|f_x^{-1}(L)|\). Divide by \(|V|^m\), then average over the first vectors. This proves (A.5) below directly, with no character theory and no restriction on the characteristic.

A second proof uses positivity on the additive dual.

For any additive character \(\chi:G\to\mathbb C^\times\), a single hyperbolic pair \(P(x,y)\) satisfies
\[
                       \mathbb E_{x,y}\chi(P(x,y))\ge0.
\]
For fixed \(x\), the function \(y\mapsto P(x,y)\) is additive, including in the Hermitian case. The average of the resulting character of \(V\) is either \(0\) or \(1\). Averaging over \(x\) proves the claim. Independence of the pairs implies
\[
                         \widehat\mu(\chi)
                  :=\mathbb E\chi(H_0)\ge0.
\]

For any additive subgroup \(L\subseteq G\), character orthogonality on \(G/L\) gives
\[
 \Pr(H_0\in z+L)
 =\frac1{|L^\perp|}
       \sum_{\chi\in L^\perp}\chi(-z)\widehat\mu(\chi).
\]
Taking absolute values, using \(|\chi(-z)|=1\), and using nonnegativity proves
\[
                \Pr(H_0\in z+L)\le\Pr(H_0\in L).                \tag{A.5}
\]

In particular, apply (A.5) to the additive subgroups
\[
 L_W=\{A:A(W)\subseteq W\},\qquad
 L_E=\{A:Aa=aA\text{ for every }a\in E\}.
\]
This removes the fixed shift \(S\) from every event used below. It also permits conditioning on any independent remaining anchor coordinates and treating their sum as \(S\).

Only \(H_0\), not \(H=S+H_0\), is claimed to have rank at most \(r\). Apply (A.5) to each fixed event before taking union bounds. No positivity statement for the union itself is needed.

\subsection{One subspace count for all form types}
For a nondegenerate reflexive form on a \(d\)-dimensional space over \(K\), the number \(I_d(t)\) of totally isotropic \(t\)-subspaces satisfies
\[
                   I_d(t)\le
                 4Q^{t(d-t)-t(t-1)/2}.                         \tag{A.6}
\]

To prove this, construct an ordered isotropic basis. After \(i\) independent vectors have been chosen, their common perpendicular has dimension \(d-i\). There are at most \(Q^{d-i}\) choices for the next vector. Ignoring its self-pairing and the independence requirement only enlarges the count. Divide
\(Q^{td-t(t-1)/2}\) by \(|\mathrm{GL}_t(Q)|\) and use (A.2).

This deliberately weak bound works unchanged for alternating, symmetric nonalternating characteristic-two, symmetric odd-characteristic, and Hermitian forms. It avoids any assertion about the canonical vector of a characteristic-two symmetric form.

Fix \(k\), and classify subspaces \(W\subseteq V\) by
\[
 R=W\cap W^\perp,\qquad \dim W=k,\qquad \dim R=t,\qquad a=k(n-k).
\]
The subspace \(R\) is totally isotropic. Once it is chosen, \(W/R\) is a \((k-t)\)-subspace of the nondegenerate space \(R^\perp/R\), of dimension \(n-2t\). Ignoring nondegeneracy of \(W/R\), (A.3) and (A.6) give
\[
 \begin{aligned}
 N_{k,t}
 &:=\#\{W:\dim W=k,\ \dim(W\cap W^\perp)=t\}\\
 &\le16Q^{\,t(n-t)-t(t-1)/2+(k-t)(n-k-t)}\\
 &=16Q^{\,a-t(t-1)/2}.                                         \end{aligned}\tag{A.7}
\]

\subsection{Exact cost for the uniform operator to preserve a subspace}
The map
\[
                       T\longmapsto C_T,\qquad
                       C_T(x,y)=B(x,Ty)
\]
is a linear bijection between the appropriate operator space and its form space. Self-adjointness is exactly the corresponding symmetry of \(C_T\). In the Hermitian case this is linear over \(\mathbb F_q\).

Moreover
\[
 TW\subseteq W
 \quad\Longleftrightarrow\quad
 C_T(W^\perp,W)=0,
\]
equivalently \(C_T(W,W^\perp)=0\), by reflexivity. Choose bases of \(R\), of complements to \(R\) in \(W\) and \(W^\perp\), and finally of a complement to \(W+W^\perp\).

The independent off-diagonal entries forced to vanish number
\[
 t(k-t)+t(n-k-t)+(k-t)(n-k-t)=a-t^2.
\]
There is additionally a \(t\)-by-\(t\) block on \(R\). Its dimension is \(t(t+1)/2\), \(t(t-1)/2\), or \(t^2\), respectively, for symmetric, alternating, or Hermitian forms. Off-diagonal Hermitian entries each have dimension two over \(\mathbb F_q\). Thus the exact codimensions over \(\mathbb F_q\) are as follows.

\[
\begin{array}{lc}
\text{Space of }C_T & \text{Codimension}\\ \hline
\text{Symmetric bilinear} & a-t(t-1)/2\\
\text{Alternating bilinear} & a-t(t+1)/2\\
\text{Hermitian} & 2a-t^2
\end{array}
\]

These cover all three ensembles. In odd characteristic, skew-symmetric forms are alternating. In characteristic two, full self-adjoint operators correspond to symmetric forms even when \(B\) is alternating. Do not incorrectly replace that full space by the alternating subspace.

Uniformity means preservation has probability \(q^{-d}\), where \(d\) is the applicable codimension. Combining this with (A.7), using \(Q=q^2\) in the Hermitian case, gives the single bound
\[
              N_{k,t}\Pr(TW\subseteq W)\le16q^t.                \tag{A.8}
\]
The probability is constant within each \((k,t)\) class. In the symmetric bilinear case the stronger bound \(16\) follows. The other two cases leave precisely the allowed factor \(q^t\).

\subsection{The anchor rarely preserves any fixed subspace}
We claim, uniformly for \(1\le k\le n/2\),
\[
                 \Pr(HW\subseteq W)
              \le4(k+1)q^{-kr/64}.                             \tag{A.9}
\]
By (A.5), it suffices to use \(H_0\).

In coordinates,
\[
 H_0=UJ_rU^*B,
\]
where \(U\) is uniform \(n\)-by-\(r\), and \(J_r\) is block diagonal with blocks
\(\begin{pmatrix}0&1\\ \epsilon&0\end{pmatrix}\) in the bilinear case, or
\(\begin{pmatrix}0&1\\1&0\end{pmatrix}\) in the Hermitian case. Each is a nondegenerate hyperbolic form of the needed symmetry.

Put \(z=n-k-t\). Evaluating the columns of \(U\) against bases of \(R\), \(W/R\), and \(W^\perp/R\) gives independent uniform row blocks
\[
 X\in K^{t\times r},\quad Y\in K^{(k-t)\times r},
 \quad Z\in K^{z\times r}.
\]
The independence follows because these basis vectors together are linearly independent and \(B\) is nondegenerate. In the Hermitian case conjugation is a bijection and does not change uniformity.

The condition \(H_0W\subseteq W\) forces, up to nonzero scalar signs in the bilinear coordinate convention,
\[
            \begin{bmatrix}X\\Y\end{bmatrix}J_rZ^*=0,
                   \qquad XJ_rX^*=0.                          \tag{A.10}
\]
These are necessary conditions, not an asserted characterization. To see them directly, express \(B(u,H_0v)\) as the pairing of the evaluation rows for \(u,v\). It vanishes for \(u\in W,v\in W^\perp\), and in particular for \(u,v\in R\).

\subsubsection{Large complementary block}

If \(z\ge n/4\), set \(M=[X;Y]\). Conditional on \(\operatorname{rank}M=s\), each row of \(Z\) satisfies \(s\) independent linear or conjugate-linear equations. Therefore (A.4) gives
\[
 \Pr(MJ_rZ^*=0)
 \le4\sum_{s=0}^{\min(k,r)}
           Q^{-[(k-s)(r-s)+sz]}.                               \tag{A.11}
\]
For every \(s\) in this range,
\[
 (k-s)(r-s)+sz\ge\frac14\min(kr,kz,rz).
\]
Indeed, if \(s<k/2\) and \(s<r/2\), the first product is at least \(kr/4\). Otherwise the second product is at least \(kz/2\) or \(rz/2\).

Since \(z\ge n/4\), \(k\le n/2\), and \(r\le n/2\), each of \(kz,rz\) is at least \(kr/2\). Hence (A.11) is at most
\[
                          4(k+1)q^{-kr/8}.                     \tag{A.12}
\]

\subsubsection{Small complementary block}

If \(z<n/4\), then \(t>n/4\), so \(t\ge k/2\) and \(t\ge r/2\). The second condition in (A.10) says the row space of \(X\) is totally isotropic for \(J_r\). Its dimension \(s\) is at most \(r/2\), since an isotropic space lies in its perpendicular.

For each such row space there are at most \(Q^{ts}\) matrices with all rows in it. Equation (A.6), followed by division by \(Q^{tr}\), yields
\[
 \Pr(XJ_rX^*=0)
 \le4\sum_{s=0}^{\min(t,r/2)}
      Q^{-[(t-s)(r-s)+s(s-1)/2]}.                              \tag{A.13}
\]
If \(s\le t/2\), the exponent is at least \(tr/4\). If \(s>t/2\), then \(t\ge r/2\ge128\), so \(s\ge2\) and
\[
 \frac{s(s-1)}2\ge\frac{s^2}4>
             \frac{t^2}{16}\ge\frac{tr}{32}.
\]
In either case the exponent is at least \(tr/32\ge kr/64\). There are at most \(t+1\le k+1\) terms. This proves (A.9).

\subsection{Completing the reducible bound}
Each summand of \(H_0\) is self-adjoint, and so are \(H,T\). A common invariant subspace \(W\) has invariant perpendicular \(W^\perp\). Indeed for \(v\in W^\perp,w\in W\),
\(B(Tv,w)=B(v,Tw)=0\), and likewise for \(H\). Thus any proper nonzero invariant subspace supplies one of dimension at most \(n/2\).

For fixed \(W\), its preservation events for \(H\) and \(T\) are independent. Use (A.8), (A.9), \(t\le k\), and at most \(k+1\) possible values of \(t\) to obtain
\[
 \begin{aligned}
 P_{\rm red}
 &\le64\sum_{k=1}^{\lfloor n/2\rfloor}
                 (k+1)^2q^{-k(r/64-1)}\\
 &\le64\sum_{k\ge1}(k+1)^2u^k,
                 \qquad u=q^{-(r/64-1)}\le1/8.
 \end{aligned}
\]
Now
\[
 \sum_{k\ge1}(k+1)^2u^k
      =\frac{u(4-3u+u^2)}{(1-u)^3}\le6u
                 \quad(0\le u\le1/8).
\]
For the last inequality, use \(4-3u+u^2\le4\) and
\((1-u)^3\ge(7/8)^3\), giving a factor \(2048/343<6\).

Since \(r/64-1\ge r/128\), we have
\[
                        P_{\rm red}\le384q^{-r/128}.           \tag{A.14}
\]
In particular, no unwanted factor polynomial in \(n\) survives this union bound.

\subsection{The adjoint-stable commutant}
Let \(A=K[H,T]\) be irreducible and proper, and put
\[
                         E=\operatorname{End}_A(V).
\]
A nonzero element of \(E\) has invariant kernel and image. Irreducibility makes it invertible. Thus \(E\) is a finite division ring, hence a field by the little Wedderburn theorem. It contains the scalar copy of \(K\).

Finite-dimensional density gives
\[
                              A=\operatorname{End}_E(V).
\]
For completeness, the density implication can be seen as follows. For an \(E\)-basis \(v_1,\dots,v_d\), the \(A\)-submodule \(A(v_1,\dots,v_d)\subseteq V^d\) must be all of \(V^d\). Otherwise, since \(V^d\) is a direct sum of simple \(A\)-modules, there is a nonzero \(A\)-linear map \(V^d\to V\) annihilating it. Such a map has the form
\((w_i)\mapsto\sum_i e_iw_i\) with \(e_i\in E\), not all zero. Applying it to \((v_i)\) contradicts \(E\)-linear independence. Thus \(A\) realizes any prescribed images of the \(E\)-basis, proving the equality. This is the classical density theorem in its finite-dimensional form. See also \cite{Jac}.

Consequently \(e=[E:K]\) divides \(n\), and \(e\ge2\) because \(A\) is proper.

The adjoint operation fixes \(H,T\). Taking adjoints of an operator commuting with both shows that its adjoint also commutes with both. Hence adjoint restricts to an automorphism \(\sigma\) of \(E\) with \(\sigma^2=1\). In the bilinear case it fixes \(K\). In the Hermitian case it restricts to \(x\mapsto x^q\) on \(K\).

For each \(e\), there are at most two possibilities for \(\sigma\) since finite-field automorphism groups are cyclic. In the Hermitian case \(E=\mathbb F_{q^{2e}}\), the only possible nontrivial involution is \(x\mapsto x^{q^e}\). It restricts to conjugation on \(K\) only if \(e\) is odd. For the estimate below at most \(2n\) degree/involution pairs is enough. These finite-field facts also follow from the Frobenius description in \cite{LN}.

Taking the entire commutant in the irreducible case supplies the involution required below.

\subsection{Counting compatible extension fields by counting forms}
We count forms and embeddings simultaneously.

Fix an abstract extension field \(E/K\) of degree \(e\mid n\), put \(d=n/e\), and fix an allowed involution \(\sigma\). Count labeled unital \(K\)-algebra embeddings
\[
                           i:E\hookrightarrow\operatorname{End}_K(V).
\]
Counting embeddings rather than image subfields only overcounts the bad events, which is safe. In particular, no missing division by a field automorphism group enters the union bound.

\subsubsection{All embeddings}

All such embeddings form one \(\mathrm{GL}_n(K)\)-orbit since the resulting \(E\)-module structures are free of the same dimension \(d\). The stabilizer of a labeled embedding is \(\mathrm{GL}_d(E)\). Thus (A.2) gives
\[
 |\mathcal I_e|
       =\frac{|\mathrm{GL}_n(Q)|}{|\mathrm{GL}_{n/e}(Q^e)|}
       \le4Q^{n^2-n^2/e}.                                     \tag{A.15}
\]

\subsubsection{A lower bound for the orbit of the fixed form}

Let \(\mathcal O(B)\) be the congruence orbit of \(B\). Its isometry group has at most
\[
                            Q^{n(n+1)/2}
\]
elements. To see this, choose successively the images \(v_1,\dots,v_n\) of a basis. Once \(i\) independent images are chosen, the prescribed pairings against them impose \(i\) independent equations on the next image, allowing at most \(Q^{n-i}\) choices. In the Hermitian case use the second argument, where the form is linear. Ignoring the diagonal equation and further independence restrictions makes this an upper bound in every characteristic and form type.

Orbit-stabilizer and (A.2) therefore give
\[
                         |\mathcal O(B)|
                  \ge\frac14Q^{n(n-1)/2}.                     \tag{A.16}
\]
This bound needs no classification of isometry groups.

\subsubsection{Compatible forms for one embedding}

Call a form \(C\) compatible with \(i,\sigma\) if
\[
                   C(i(a)u,v)=C(u,i(\sigma(a))v)
                         \quad(a\in E).                       \tag{A.17}
\]
Trace duality uniquely associates an \(E\)-valued form \(\beta\) to \(C\) through
\[
       \operatorname{Tr}_{E/K}\bigl(a\beta(u,v)\bigr)
                         =C(u,i(a)v)\quad(a\in E).             \tag{A.18}
\]
The trace pairing is nondegenerate since the finite-field trace is surjective, and multiplication by a nonzero element of \(E\) is bijective. Surjectivity also follows directly from the nonzero trace polynomial
\(x+x^Q+\cdots+x^{Q^{e-1}}\), whose degree is less than \(|E|\).

Equation (A.18) shows \(\beta\) is \(E\)-linear in the second argument. Using (A.17) and nondegeneracy of the trace pairing shows
\[
                         \beta(bu,v)=\sigma(b)\beta(u,v).
\]
In the bilinear case the symmetry is
\(\beta(v,u)=\epsilon\sigma(\beta(u,v))\).
In the Hermitian case it is
\(\beta(v,u)=\sigma(\beta(u,v))\).
Here one uses
\(\operatorname{Tr}(\sigma(z))=\tau(\operatorname{Tr}(z))\),
where \(\tau=\mathrm{id}\) or conjugation on \(K\).

For clarity, in the Hermitian case
\[
 \begin{aligned}
 \operatorname{Tr}(a\beta(v,u))
 &=C(v,i(a)u)\\
 &=\overline{C(i(a)u,v)}
  =\overline{C(u,i(\sigma(a))v)}\\
 &=\overline{\operatorname{Tr}(\sigma(a)\beta(u,v))}
  =\operatorname{Tr}(a\,\sigma(\beta(u,v))),
 \end{aligned}
\]
which verifies the claimed symmetry without an implicit convention change. The bilinear computation is the same with the factor \(\epsilon\).

If \(C\) is nondegenerate, so is \(\beta\), since \(\beta(u,-)=0\) implies \(C(u,-)=0\). For counting an upper bound, we allow degenerate \(\beta\) as well.

The resulting bounds for all compatible forms \(C\), before imposing nondegeneracy or membership in \(\mathcal O(B)\), are as follows.

\par\noindent\(\bullet\) Bilinear, \(\sigma=\mathrm{id}\), at most
  \(q^{e d(d+1)/2}=q^{n^2/(2e)+n/2}\).
  A skew-symmetric or alternating constraint can only reduce the count.
\par\noindent\(\bullet\) Bilinear, \(\sigma\ne\mathrm{id}\), at most
  \(q^{e d^2/2}=q^{n^2/(2e)}\).
  There is one free \(E\)-entry per off-diagonal pair and at most one fixed-field dimension per diagonal entry satisfying \(x=\epsilon\sigma(x)\).
\par\noindent\(\bullet\) Hermitian, exactly \(q^{e d^2}=q^{n^2/e}\) possible \(\sigma\)-Hermitian \(\beta\).
  The fixed field of \(\sigma\) has size \(q^e\).

Thus in the bilinear cases the common upper bound
\[
                          q^{n^2/(2e)+n/2}                    \tag{A.19}
\]
suffices.

This is trace \textbf{duality}, not division by \(\operatorname{Tr}(1)=e\). It is valid when the characteristic divides \(e\).

\subsubsection{Double count the incidence relation}

Let \(N_{e,\sigma}(B)\) be the number of labeled embeddings compatible with the fixed \(B,\sigma\), and let \(c_i\) be the number of forms in \(\mathcal O(B)\) compatible with a fixed embedding \(i\). The joint action of \(\mathrm{GL}_n(K)\) preserves compatibility. Transitivity on embeddings and on \(\mathcal O(B)\) gives the exact identity
\[
              N_{e,\sigma}(B)|\mathcal O(B)|
                         =|\mathcal I_e|c_i.                  \tag{A.20}
\]
Apply (A.15), (A.16), and (A.19). In the bilinear cases,
\[
                N_{e,\sigma}(B)
               \le16q^{\,\frac{n^2}{2}(1-1/e)+n}.              \tag{A.21}
\]
In the Hermitian case, remembering \(Q=q^2\),
\[
                N_{e,\sigma}(B)
                    \le16q^{\,n^2(1-1/e)+n}.                 \tag{A.22}
\]

\subsubsection{Multiply by the commuting probability for \(T\)}

Fix one compatible embedded field \(E\). For an \(E\)-linear operator \(T\), being self-adjoint for \(B\) is equivalent to being self-adjoint for the lifted nondegenerate \(\beta\). To prove the nontrivial direction, use commutation with \(E\) in (A.18) to obtain
\[
 \operatorname{Tr}(a\beta(Tu,v))
 =B(Tu,av)=B(u,T(av))=B(u,aTv)
 =\operatorname{Tr}(a\beta(u,Tv))
\]
for every \(a\), then apply trace nondegeneracy.

In the bilinear cases, the commuting self-adjoint space has dimension over \(\mathbb F_q\) at most
\[
                            n^2/(2e)+n/2.
\]
This follows by identifying \(T\) with the form \(\beta(-,T-)\) and using the entry counts just proved. The ambient space from which \(T\) is sampled has dimension at least \(n(n-1)/2\), even for the alternating option. Intersecting with that option does not increase the numerator. Therefore
\[
 \Pr([T,E]=0)
       \le q^{-\frac{n^2}{2}(1-1/e)+n}.                         \tag{A.23}
\]
In the Hermitian case the ambient dimension is \(n^2\), and the commuting self-adjoint dimension is \(n^2/e\), giving
\[
 \Pr([T,E]=0)=q^{-n^2(1-1/e)}.                                 \tag{A.24}
\]

Multiplying (A.21) by (A.23), or (A.22) by (A.24), proves in every case
\[
 \boxed{\sum_{\substack{i:E\hookrightarrow\operatorname{End}_K(V)\\
                  i\text{ compatible with }B,\sigma}}
                 \Pr([T,i(E)]=0)\le16q^{2n}.}                 \tag{A.25}
\]
For Hermitian forms the proof actually gives \(16q^n\).

\subsection{The anchor rarely commutes with a fixed extension field}
Fix any embedded \(E/K\) of degree \(e\ge2\). We claim
\[
               \Pr([H,E]=0)\le8(r+1)q^{-nr/8}.                \tag{A.26}
\]
Again, (A.5) reduces to \(H_0\). Write \(A=UJ_rU^*\), so \(H_0=AB\), where \(B\) is the invertible matrix of the original form.

The distribution of \(A\) is invariant under congruence since
\(U\mapsto gU\) sends \(A\) to \(gAg^*\).
Also \(\operatorname{im}H_0=\operatorname{im}A\).
Consequently, conditional on \(\operatorname{rank}H_0=s\) having positive probability, its image is a uniform \(s\)-subspace of \(V\). This uses transitivity of \(\mathrm{GL}_n(K)\) on subspaces, not conjugation invariance of \(H_0\).

If \(H_0\) commutes with \(E\), its image is an \(E\)-subspace. If \(e\nmid s\), this is impossible. If \(e\mid s\), the fraction of \(s\)-subspaces that are \(E\)-subspaces is
\[
 \frac{\genfrac{[}{]}{0pt}{}{n/e}{s/e}_{Q^e}}{\genfrac{[}{]}{0pt}{}{n}{s}_Q}
       \le4Q^{-(1-1/e)s(n-s)}.                                \tag{A.27}
\]
For \(r/2\le s\le r\le n/2\), this is at most \(4q^{-nr/8}\).
Summing over these ranks introduces no extra factor since their conditional weights sum to at most one.

For the low-rank part, let \(u=\operatorname{rank}U\). Sylvester's inequality gives
\[
                         \operatorname{rank}(UJ_rU^*)\ge2u-r.
\]
Thus rank less than \(r/2\) forces \(u<3r/4\). For these \(u\),
\[
              (n-u)(r-u)\ge(n/2)(r/4)=nr/8.
\]
Equation (A.4), with at most \(r+1\) possible ranks, bounds their total probability by
\(4(r+1)q^{-nr/8}\).
Together with the high-rank contribution this is
\[
                4(r+2)q^{-nr/8}\le8(r+1)q^{-nr/8},
\]
proving (A.26). No assumption of compatibility with \(B\) was needed for (A.26).

\subsection{Completing the irreducible bound and the theorem}
For each fixed embedded field \(E\), the events \([H,E]=0\) and \([T,E]=0\) are independent. Sum their product using (A.25), (A.26), and at most \(2n\) degree/involution choices to get
\[
                  P_{\rm irr}
        \le256n(r+1)q^{-n(r/8-2)}.                             \tag{A.28}
\]
This union includes every irreducible proper outcome by Section A.8. It can also include reducible outcomes, which only makes it an upper bound.

Since \(r\ge256\),
\(r/8-2\ge r/16\).
Moreover \(n\ge2r\) and
\[
 n(r+1)\le2^{(n+r)/2}\le2^{nr/32}\le q^{nr/32}.
\]
For the first inequality, use \(n\le2^{n/2}\) for \(n\ge4\) and
\(r+1\le2^{r/2}\) for \(r\ge6\). For the second, use
\((n+r)/2\le3n/4\le nr/32\), valid for \(r\ge24\).
Equation (A.28) therefore gives
\[
                 P_{\rm irr}\le256q^{-nr/32}
                             \le256q^{-r/128}.                \tag{A.29}
\]
Finally, (A.14) and (A.29) prove (A.1) with \(C=384+256=640\).

\clearpage
\phantomsection

\end{document}